\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{caption}
\usepackage{eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\newcommand{\chronitem}{\par\hangindent=1.05em\hangafter=1\noindent\makebox[1.05em][l]{\textbullet}}

\hypersetup{
  pdftitle={Thirty Neurons Drive Runaway Activity in a Simulated Fruit-Fly Brain},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\mudiag}{\mu_{2,\mathrm{diag}}}
\newcommand{\munorm}{\mu_{\mathrm{norm},\mathrm{diag}}}
\newcommand{\muhat}{\hat{\mu}}
\newcommand{\nuhat}{\hat{\nu}}
\newcommand{\Udiag}{U_{\mathrm{diag}}}
\newcommand{\chiEI}{\chi_{\mathrm{EI}}}
\newcommand{\alphamax}{\alpha_{\max}}
\newcommand{\gammaeLN}{\gamma_{\mathrm{eLN}}}

\title[Thirty Neurons Drive Runaway Activity]{Thirty Neurons Drive Runaway Activity in a Simulated Fruit-Fly Brain}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25367782}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/EFTVL.EXMIV}{mathpreprints.org/EFTVL.EXMIV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Whole-brain wiring diagrams are now complete, but a wiring diagram omits neuronal gains, membrane time constants and neuromodulatory state, so it has been unclear which dynamical properties the wiring fixes on its own. For firing-rate models $T\dot{x}=-x+W\phi(x)+I$ with arbitrary unknown positive time constants and arbitrary monotone $g$-Lipschitz activations, we prove four scale-free laws: a diagonal contraction bound $\mudiag(W)$ with an outward-rounded IEEE-754 Cholesky certificate, together with a principal-subgraph saturation floor $F(W)\le\mathcal{H}(W)\le\mudiag(W)$ (when $\mathcal{H}(W)>0$, no stability criterion that is uniform over all such activations and time constants can certify global asymptotic stability for $g\ge 1/\mathcal{H}(W)$); a Harary--Wielandt cycle characterization of the sign-cancellation ratio $\alphamax(W)/\rho(|W|)$; exact gain-sensitivity and rank-$k$ static-singularity laws; and modular contraction and peripheral input-to-state stability bounds. We apply them to four chemical connectomes: the adult fruit fly \textit{Drosophila melanogaster} (FlyWire v783, $138{,}639$ neurons), the larval fly, and the hermaphrodite and male nematode \textit{Caenorhabditis elegans}. Every peripheral superclass of the adult fly sits $4.2\times$ to $1{,}304\times$ below the gain-attenuated whole-brain contraction estimate, and certified diagonal bounds lie within $0.3\%$--$5.6\%$ of the saturation floor on $9$ of $10$ Cholesky-certified signed circuits. In the adult fly, $30$ cholinergic $\mathrm{lLN1\_bc}$ neurons carry $77.6\%$ of the leading-mode weight of the whole-brain model; attenuating only these cells suppresses antennal-lobe runaway in full $138{,}639$-neuron spiking simulations on $20$ of $20$ paired seeds ($38.7\times$ median drop when silenced, while degree-matched controls stay ignited), and the effect replicates on $10$ of $10$ fresh seeds on a second computer. Neuromodulatory inputs align with the predicted gain-sensitive neurons in both species under degree-, strength- and anatomy-controlled permutation tests.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/EFTVL.EXMIV}{mathpreprints.org/EFTVL.EXMIV} and \href{https://github.com/david44hello/paper_connectome-gain-stability/tree/main/timestamps}{timestamp proofs}):
\chronitem \textbf{2026-12-18, 04:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25367782}{doi:10.5281/zenodo.25367782} (latest \href{https://doi.org/10.5281/zenodo.25367781}{25367781}) \textperiodcentered{} \href{https://github.com/david44hello/paper_connectome-gain-stability/tree/v1}{GitHub v1}
\chronitem \textbf{2026-12-20, 15:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25454818}{doi:10.5281/zenodo.25454818} \textperiodcentered{} \href{https://github.com/david44hello/paper_connectome-gain-stability/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.05127}{Hexagon 2612.05127}
\chronitem \textbf{2026-12-22, 15:33 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25531111}{doi:10.5281/zenodo.25531111} \textperiodcentered{} \href{https://github.com/david44hello/paper_connectome-gain-stability/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://mathpreprints.org/EFTVL.EXMIV/mv3/}{mv3}
\chronitem \textbf{2026-12-23, 02:48 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25549541}{doi:10.5281/zenodo.25549541} \textperiodcentered{} \href{https://github.com/david44hello/paper_connectome-gain-stability/tree/v4}{GitHub v4}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_connectome-gain-stability/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 35 of 37 checked statements are proved unconditionally (34 statements from Theorems~1--4 and the unsigned-matrix bound in Section~3, with time-varying-drive statements for continuous solutions with right derivatives and the Theorem~3(1) eigenvalue-drift formula for a supplied differentiable eigenpair branch alongside the spectral abscissa derivative), and 2 (the floating-point steps of Theorem~1(5) and Corollary~1) are proved from explicit floating-point backward-error and IEEE-754 rounding bounds (Higham's backward-error bound, and our own bounds for the rounding errors made in forming the matrices) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The empirical connectome analyses and numerical results of Section~4 are not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

The completion of synapse-resolution wiring diagrams for whole animal brains---from \textit{Caenorhabditis elegans}~\cite{Cook2019} and the larval \textit{Drosophila melanogaster} brain~\cite{Winding2023} to the adult \textit{Drosophila} FlyWire connectome~\cite{Dorkenwald2024,Schlegel2024,Eckstein2024} and the adult brain-and-nerve-cord connectome~\cite{Bates2026}---has sharpened a central theoretical question in systems neuroscience. Bargmann and Marder~\cite{Bargmann2013,Marder2012} articulated the foundational caution of connectomics: because an anatomical wiring diagram omits intrinsic neuronal conductances, membrane time constants, synaptic millivolt efficacies, and neuromodulatory state, the same structural graph can support qualitatively distinct dynamical regimes, and recent connectome-constrained modeling confirms substantial parameter degeneracy and physiology-tuning sensitivity~\cite{Beiran2025,Lappalainen2024,Liu2026}. Yet in a striking empirical counterpoint, Shiu et al.~\cite{Shiu2024} and recent brain-and-nerve-cord extensions~\cite{Minnick2026} showed that whole-brain leaky integrate-and-fire (LIF) simulations of the adult \textit{Drosophila} connectome parameterized by a single uniform synaptic weight ($w_{\mathrm{syn}}=0.275\,\mathrm{mV}$) predict optogenetic feeding, grooming, and embodied sensorimotor behaviors, whereas uniform-weight simulations have also been observed to develop localized dynamical instability in the antennal lobe~\cite{Vakulich2026}.

This juxtaposition poses three concrete questions: \emph{which stability properties of a connectome-constrained rate model are determined by its signed synaptic graph independently of unknown global synaptic calibration and membrane time constants, where must local gain attenuation intervene to suppress linear instability, and how does biological neuromodulator wiring align with the resulting structural gain-sensitivity bottlenecks?}

Here we address all three questions by combining classical diagonal-stability theory~\cite{Forti1995,Kaszkurewicz2000}, structured singular value analysis~\cite{Packard1993}, and signed-graph spectral theory~\cite{Harary1953,Horn2012}---building on random-matrix and balanced-amplification studies of Dale's law~\cite{Rajan2006,Murphy2009,Hennequin2014} and complementing functional signal-propagation mapping in \textit{C.~elegans}~\cite{Randi2023}---with a new principal-subgraph saturation floor, rigorous IEEE-754 Cholesky backward-error certification, literature-curated fast-synaptic polarity matrices that eliminate documented electron-microscopy (EM) neurotransmitter classifier artifacts~\cite{Eckstein2024,Barnstedt2016}, and strictly non-circular cross-species neuromodulatory benchmarks across four connectome datasets from two species (\textit{D.~melanogaster} adult and larva, and \textit{C.~elegans} hermaphrodite and male). Rather than claiming diagonal contraction theory, classical $D$-stability / principal-submatrix interlacing, $\mu$-analysis, canonical \textit{Drosophila} microcircuits, or Shiu et al.'s LIF model as newly discovered, our contribution is the connectome-specific synthesis of Dale three-block saturation-obstruction benchmarks, outward-rounded Higham Cholesky and low-rank pencil certification, curated signed-matrix contrasts, fixed-scaling modular ISS bounds, and anatomically controlled neuromodulatory switching benchmarks.

\section{Exact Mathematical Laws of Connectome Gain Stability}
\label{sec:theory}

We model a continuous-time firing-rate (Wilson--Cowan / Hopfield / leaky-threshold) network on $N$ neurons with signed synaptic weight matrix $W\in\R^{N\times N}$:
\begin{equation}
  T\dot{x}(t) = -x(t) + W\phi(x(t)) + I(t),
  \label{eq:dynamics}
\end{equation}
where $T=\diag(\tau_1,\dots,\tau_N)\succ 0$ holds arbitrary unknown positive membrane time constants, $I(t)\in\R^N$ is a locally integrable external drive (constant in equilibrium statements; common bounded drive in incremental estimates), and $\phi(x)=(\phi_1(x_1),\dots,\phi_N(x_N))^\top$ consists of arbitrary componentwise monotonically nondecreasing, globally $g$-Lipschitz activation functions ($g>0$):
\begin{equation}
  0 \;\le\; \frac{\phi_i(a)-\phi_i(b)}{a-b} \;\le\; g \qquad \forall\, a\neq b\in\R,\quad \forall\, i\in\{1,\dots,N\}.
  \label{eq:slope}
\end{equation}
Condition~\eqref{eq:slope} encompasses smooth sigmoids, hyperbolic tangents, softplus, and unbounded non-smooth threshold-linear (ReLU) transfer functions. For a Dale-signed connectome, $W = c_{\mathrm{syn}} A \diag(s)$, where $A_{ij}\ge 0$ is the synapse count from presynaptic neuron $j$ to postsynaptic neuron $i$, $s_j\in\{+1,-1\}$ is neuron $j$'s fast neurotransmitter sign, and $c_{\mathrm{syn}}>0$ is an unknown global synapse-to-voltage calibration scale. Throughout, we reserve $g>0$ for the global Lipschitz slope cap in~\eqref{eq:slope}, $\gammaeLN\in[0,1]$ for local synaptic gain attenuation of $\mathrm{lLN1\_bc}$ neurons, and $\delta g_i$ for relative per-neuron gain perturbations. Denote by $|W|$ the entrywise modulus, $\alphamax(W)=\max_{\lambda\in\sigma(W)}\RePart(\lambda)$ the spectral abscissa, and $\rho(W)=\max_{\lambda\in\sigma(W)}|\lambda|$ the spectral radius. For any positive diagonal scaling $D\succ 0$, define the scaled symmetric part and fixed-scaling contraction parameters
\begin{equation}
  H(D) := \frac{DWD^{-1}+(DWD^{-1})^\top}{2},
  \quad
  \muhat_D(W) := \lambda_{\max}\!\big(H(D)\big),
  \quad
  \nuhat_D(W) := \|DWD^{-1}\|_2,
  \label{eq:fixed_D_defs}
\end{equation}
and their infima over positive diagonal scalings (the Forti--Tesi / Persidskii diagonal logarithmic norm~\cite{Forti1995,Kaszkurewicz2000} and the diagonal operator norm):
\begin{equation}
  \mudiag(W) \;:=\; \inf_{D\succ 0\text{ diag}}\, \muhat_D(W),
  \qquad
  \munorm(W) \;:=\; \inf_{D\succ 0\text{ diag}}\, \nuhat_D(W).
  \label{eq:mu_defs}
\end{equation}

\subsection{Theorem 1: Scale-Free Contraction, Higham Cholesky Certification, and the Universal Principal-Subgraph Saturation Floor}

\begin{theorem}[Scale-free contraction, Cholesky certification, and saturation floor]
\label{thm:contraction}
Let $W\in\R^{N\times N}$ and $g>0$.
\begin{enumerate}
  \item \textbf{Universal contraction sandwich and Dale column-sign separation:} For every matrix $W\in\R^{N\times N}$ (reducible or irreducible, including nilpotent graphs),
  \begin{equation}
    \alphamax(W) \;\le\; \mudiag(W) \;\le\; \munorm(W) \;\le\; \rho(|W|).
    \label{eq:sandwich}
  \end{equation}
  Under Dale column-sign flips $W\mapsto W\diag(s)$ ($s_j\in\{\pm 1\}$), $\nuhat_D(W\diag(s))=\nuhat_D(W)$ is identically invariant because $\diag(s)$ is orthogonal and commutes with $D^{-1}$; in contrast, $\mudiag$ is sign-sensitive and separates arbitrarily from $\munorm$ (e.g., for $W=-cI_N$ with $c>0$, $\mudiag(W)=-c<0$ whereas $\munorm(W)=+c$).
  \item \textbf{Scale-free ratio invariance:} For any global calibration $c_{\mathrm{syn}}>0$, $\mudiag(c_{\mathrm{syn}}W)=c_{\mathrm{syn}}\mudiag(W)$ and $\alphamax(c_{\mathrm{syn}}W)=c_{\mathrm{syn}}\alphamax(W)$; hence inter-regional ratios $\mudiag(W_{S_1})/\allowbreak\mudiag(W_{S_2})$ (when the denominator is nonzero) are identically invariant to $c_{\mathrm{syn}}$.
  \item \textbf{Global exponential stability for constant drive:} If $g\,\mudiag(W)<1$ (equivalently, $\exists\,D\succ 0$ diagonal with $g\,\muhat_D(W)<1$), then for every constant input $I\in\R^N$, every $T\succ 0$, and every $\phi$ obeying~\eqref{eq:slope}, system~\eqref{eq:dynamics} has a unique equilibrium $x^*\in\R^N$ that is globally exponentially stable ($\|x(t)-x^*\|_2 \le Ce^{-\kappa t}\|x(0)-x^*\|_2$ for constants $C,\kappa>0$ independent of $x(0)$). Multistability, limit cycles, and chaos are impossible.
  \item \textbf{Time-varying common drive $I(t)$:} For any two solutions $x(t),\tilde{x}(t)$ driven by the same locally integrable $I(t)$ with arbitrary $T\succ 0$: (a) under linear/uniform-slope dynamics ($\phi(x)=gx$), $g\,\mudiag(W)<1$ certifies global exponential incremental contraction; (b) for arbitrary nonlinear $\phi$ obeying~\eqref{eq:slope}, $g\,\munorm(W)<1$ (via $D\succ 0$ with $g\,\nuhat_D(W)<1$) certifies global exponential incremental contraction in $\|DT^{1/2}(x(t)-\tilde{x}(t))\|_2$.
  \item \textbf{Clarke subgradient, exact Cholesky pivot certificate, and IEEE-754 backward-error certification:} For $D=\diag(e^x)\succ 0$, $g(x)=v\odot((DWD^{-1})v-(DWD^{-1})^\top v)$ is a Clarke subgradient of $x\mapsto\muhat_{\diag(e^x)}(W)$ at any unit top eigenvector $v$ of $H(D)$ (with full subdifferential equal to the convex hull over the top eigenspace at multiplicity). In exact arithmetic, $\mudiag(W)\le\muhat_D(W)<\mu$ if and only if $\mu I - H(D)$ admits a Cholesky factorization $LL^\top$ with \emph{strictly positive diagonal pivots} $L_{ii}>0$. In IEEE-754 binary64 arithmetic ($u=2^{-53}$, $\gamma_{k}=ku/(1-ku)<1$) under verified safe normal-range operands and intermediate products (ensuring no entry of $D$, $W$, $D_i W_{ij}$, $D_i W_{ij}/D_j$, or $\widehat{L}$ underflows to subnormal or overflows), if numerical Cholesky of $\widehat{A}_0:=\mathrm{fl}(\mu_0 I-\widehat{H}(D))$ completes with strictly positive pivots $\widehat{L}_{ii}>0$, then by Higham's backward-error bound~\cite{Higham2002} ($\widehat{L}\widehat{L}^\top=\widehat{A}_0+\Delta A$, $\|\Delta A\|_2\le\gamma_{n+1}\|\widehat{L}\|_F^2$), enclosing matrix-formation and diagonal-subtraction errors ($\epsilon_H:=\gamma_4(1-\gamma_3)^{-1}\|\widehat{W}_D\|_F+\gamma_1\max_i|\widehat{A}_{0,ii}|$, with order-independent outward Frobenius rounding via $(1-\gamma_{n^2+1})^{-1}$) with outward-upward IEEE-754 rounding $\mathrm{fl}_\uparrow(\cdot)$ yields
  \begin{equation}
    \Udiag(W;D) \;:=\; \mathrm{fl}_\uparrow\!\Big(\mu_0 + \gamma_{n+1}\|\widehat{L}\|_F^2 + \epsilon_H\Big)
    \label{eq:higham_cert}
  \end{equation}
  as a globally certified upper bound ($\mudiag(W)\le\muhat_D(W)<\Udiag(W;D)$) in exact real arithmetic. By contrast, an iterative Lanczos Ritz value $\hat{\lambda}$ with residual $r=H(D)v-\hat{\lambda}v$ satisfies $\hat{\lambda}\le\lambda_{\max}(H(D))$ and certifies only local eigenpair accuracy $\min_k|\lambda_k-\hat{\lambda}|\le\|r\|_2$ for some eigenvalue $\lambda_k$; unfactored large-matrix Lanczos values are therefore reported strictly as numerical estimates rather than certified upper bounds.
  \item \textbf{Principal-subgraph saturation floor and three-block Dale specialization:} Building on classical $D$-stability, principal-submatrix inheritance $\mathcal{H}(W)\le\mudiag(W)$~\cite{Kaszkurewicz2000}, and sector-stability obstructions~\cite{Forti1995,Horn2012}, define the principal-subgraph maximum over all nonempty subsets and its inexpensive three-block Dale lower bound:
  \begin{equation}
    \mathcal{H}(W) \;:=\; \max_{\emptyset\neq S\subseteq\{1,\dots,N\}} \alphamax(W_{SS}),
    \qquad
    F(W) \;:=\; \max\!\big(\alphamax(W),\,\rho(W_{EE}),\,\alphamax(W_{II})\big),
    \label{eq:floor_defs}
  \end{equation}
  where $W_{EE}\ge 0$ and $W_{II}\le 0$ are the excitatory--excitatory and inhibitory--inhibitory principal submatrices of a Dale partition (omitting any empty block). Then for every $W\in\R^{N\times N}$ and any certified upper bound $\Udiag(W;D)\ge\mudiag(W)$,
  \begin{equation}
    F(W) \;\le\; \mathcal{H}(W) \;\le\; \mudiag(W) \;\le\; \Udiag(W;D).
    \label{eq:floor}
  \end{equation}
  Whenever $\mathcal{H}(W)>0$, choosing a maximizing subset $S^*$ ($\alphamax(W_{S^*S^*})=\mathcal{H}(W)$) with $\phi_i(s)=gs$ ($i\in S^*$), $\phi_j\equiv 0$ ($j\notin S^*$), $T_{S^*}=I_{S^*}$, and $I=0$ constructs an admissible linear witness that is strictly exponentially unstable for all $g>1/\mathcal{H}(W)$ and possesses a nondecaying linear mode at $g=1/\mathcal{H}(W)$. Thus no stability criterion (diagonal or non-diagonal) valid uniformly over all monotone $g$-Lipschitz activations~\eqref{eq:slope} and all $T\succ 0$ can certify global asymptotic stability for $g\ge 1/\mathcal{H}(W)$. (No finite obstruction follows when $\mathcal{H}(W)\le 0$, nor does this witness exclude stability for a particular fixed activation law or operating point.)
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~1.} Since $W_D=DWD^{-1}$ is similar to $W$, any eigenpair $W_Dv=\lambda v$ ($\|v\|_2=1$) obeys $\RePart(\lambda)=v^*H(D)v\le\muhat_D(W)$, giving $\alphamax(W)\le\mudiag(W)$. Clearly $v^\top H(D)v=v^\top W_D v\le\|W_D\|_2$, giving $\mudiag(W)\le\munorm(W)$. For the third inequality, fix $\varepsilon>0$ and let $|W|_\varepsilon:=|W|+\varepsilon\mathbf{1}\mathbf{1}^\top>0$ have Perron root $\rho_\varepsilon$ and strictly positive right/left Perron vectors $r,\ell$. With $D_\varepsilon=\diag(\sqrt{\ell_i/r_i})$, $B=D_\varepsilon|W|_\varepsilon D_\varepsilon^{-1}$, and $w_i=\sqrt{\ell_i r_i}$, direct algebra gives $Bw=\rho_\varepsilon w$ and $B^\top w=\rho_\varepsilon w$. Cauchy--Schwarz (Schur's test) gives $|x^\top(D_\varepsilon WD_\varepsilon^{-1})y|\le\rho_\varepsilon\|x\|_2\|y\|_2$ for all $x,y\in\R^N$; letting $\varepsilon\downarrow 0$ yields $\munorm(W)\le\rho(|W|)$. Under Dale column flips, $\|DW\diag(s)D^{-1}\|_2=\|(DWD^{-1})\diag(s)\|_2=\|DWD^{-1}\|_2$ by orthogonality of $\diag(s)$. For $W=-cI_N$, $H(D)=-cI_N$ while $\|W_D\|_2=c$.

\emph{Part~2.} Immediate from positive homogeneity of $\muhat_D$ and $\alphamax$.

\emph{Part~3.} Choose diagonal $D\succ 0$, $P=D^2$, and $\eta>0$ so that $A:=\frac{1}{g}P-\frac{1}{2}(PW+W^\top P)\succeq\eta P$. For equilibrium existence (covering unbounded ReLU), consider the homotopy $F_s(x)=x-sW\phi(x)-I=0$ ($s\in[0,1]$). Setting $u=\phi(x)-\phi(0)$ and $\tilde{I}_s=I+sW\phi(0)$, condition~\eqref{eq:slope} gives $x_iu_i\ge g^{-1}u_i^2$, so $\eta_0\|Du\|_2^2\le u^\top(\frac{1}{g}P-s\frac{PW+W^\top P}{2})u\le u^\top P\tilde{I}_s\le\|Du\|_2\|D\tilde{I}_s\|_2$ with $\eta_0=\min(g^{-1},\eta)>0$. This yields a uniform \emph{a priori} bound $\|x\|_2\le R_0$, so Brouwer degree invariance gives $\deg(F_1,B_{R_0+1},0)=\deg(F_0,B_{R_0+1},0)=1$. Uniqueness follows because two equilibria $x^*,\tilde{x}^*$ satisfy $z=Wu$ and $0=u^\top P(Wu-z)\le -\eta\|Du\|_2^2\implies u=0\implies z=0$. For global exponential stability, shift to $z=x-x^*$ and $\psi_i(s)=\phi_i(x_i^*+s)-\phi_i(x_i^*)$ ($u=\psi(z)$, $z_iu_i\ge g^{-1}u_i^2$), set $\varepsilon=\eta/(1+\|W_D\|_2^2)>0$, and define the augmented Persidskii Lyapunov function ($V\in C^1(\R^N)$ since each $g$-Lipschitz $\psi_i$ is continuous)
\begin{equation}
  V(z) \;:=\; \frac{\varepsilon}{2} z^\top P T z + \sum_{i=1}^N \tau_i p_i \int_0^{z_i}\psi_i(s)\,ds,
\end{equation}
which obeys $\frac{\varepsilon}{2}z^\top PTz \le V(z) \le \frac{\varepsilon+g}{2}z^\top PTz$. Differentiating along~\eqref{eq:dynamics} and applying Young's inequality gives
\begin{equation}
  \dot{V}(z) \le -\frac{\varepsilon}{2}\|Dz\|_2^2 + \frac{\varepsilon}{2}\|W_D\|_2^2\|Du\|_2^2 - \eta\|Du\|_2^2 \le -\frac{\varepsilon}{2}\|Dz\|_2^2 - \frac{\eta}{2}\|Du\|_2^2 \le -\frac{\varepsilon}{(\varepsilon+g)\tau_{\max}}V(z),
\end{equation}
yielding exponential decay by Gr\"onwall's inequality.

\emph{Part~4.} For $z=x-\tilde{x}$, $u=\phi(x)-\phi(\tilde{x})$, and $V(z)=\frac{1}{2}z^\top PTz$, $u=gz$ gives $\dot{V}\le -g\eta\|Dz\|_2^2$, while general $\phi$ obeys $\|Du\|_2\le g\|Dz\|_2$ and $\dot{V}\le -(1-g\nuhat_D(W))\|Dz\|_2^2$.

\emph{Part~5.} Differentiating $v^\top H(\diag(e^x))v=\sum_{i,j}v_iv_je^{x_i-x_j}W_{ij}$ via Danskin's theorem gives $g(x)=v\odot(W_Dv-W_D^\top v)$. In exact arithmetic, $\mu I-H(D)=LL^\top$ with $L_{ii}>0$ makes $L$ nonsingular, so $y^\top(\mu I-H(D))y=\|L^\top y\|_2^2>0$ for all $y\neq 0$. In IEEE-754 arithmetic, Higham's Theorem~10.3~\cite{Higham2002} (which holds identically for partitioned/blocked LAPACK Cholesky~\cite{Higham2002}, Ch.~10) guarantees $\widehat{L}\widehat{L}^\top = A_0 + \Delta A$ with $|\Delta A|\le\gamma_{n+1}|\widehat{L}||\widehat{L}^\top|$; hence $\|\Delta A\|_2\le\|\Delta A\|_F\le\gamma_{n+1}\|\widehat{L}\|_F^2$. For every unit $y$, $y^\top(\Udiag I-H(D))y\ge\|\widehat{L}^\top y\|_2^2>0$ because $\widehat{L}_{ii}>0$, proving $\muhat_D(W)<\Udiag(W;D)$ in exact arithmetic. Krylov--Bogoliubov gives $\min_k|\lambda_k-\hat{\lambda}|\le\|r\|_2$.

\emph{Part~6.} For any nonempty $S\subseteq\{1,\dots,N\}$ and any diagonal $D\succ 0$, Cauchy interlacing and Part~1 give $\muhat_D(W)\ge\lambda_{\max}(H_{SS}(D_S))\ge\alphamax(W_{SS})$, establishing~\eqref{eq:floor} (with $\alphamax(W_{EE})=\rho(W_{EE})$ by Perron--Frobenius when $E\neq\emptyset$). Strict inequality $F(W)<\mathcal{H}(W)$ can occur even on $4\times 4$ zero-diagonal Dale matrices, so $\Udiag(W;D)/F(W)$ provides a conservative upper bound on the possible gain-threshold ratio $\Udiag/\mathcal{H}$ rather than a measured distance to $\mathcal{H}(W)$. For necessity when $\mathcal{H}(W)>0$, setting $T=I_N$ yields the witness $\dot{x}=(-I+W\diag(g\mathbf{1}_{S^*}))x$, which has block-lower-triangular Jacobian with diagonal blocks $-I_{S^*}+gW_{S^*S^*}$ and $-I_{\bar{S}^*}$, giving $\RePart\lambda=-1+g\mathcal{H}(W)>0$ for $g>1/\mathcal{H}(W)$ and a nondecaying mode ($\RePart\lambda=0$) at $g=1/\mathcal{H}(W)$.
\end{proof}

Part~6 has a sharp neurobiological consequence: because $F(W)\le \mathcal{H}(W)\le\mudiag(W)\le\Udiag(W;D)$, whenever a certified bound $\Udiag(W;D)$ sits close to the three-block lower bound $F(W)$, no uniform saturation-proof contraction theorem can improve the gain-stability threshold by more than $\Udiag(W;D)/F(W)$. Furthermore, when $\max(\rho(W_{EE}),\,\alphamax(W_{II}))\gg\alphamax(W)$, the gap above $\alphamax(W)$ reflects structural vulnerability to \emph{inhibitory saturation} ($\rho(W_{EE})/\alphamax(W)>1$, exposing excitatory runaway) or \emph{excitatory saturation} ($\alphamax(W_{II})/\alphamax(W)>1$, exposing mutual disinhibition).

To complement Theorem~\ref{thm:contraction}'s saturation-proof diagonal bounds with a rigorous non-diagonal quadratic certificate of linear uniform-$\tau$ stability (directly certifying $\alphamax(W)<U_L^{\mathrm{exact}}$ without full-spectrum computation), we establish an inversion-free generalized-pencil certificate:

\begin{corollary}[Inversion-free generalized-pencil linear stability certificate]
\label{cor:lowrank}
Let $D\succ 0$ be an exported diagonal scaling, $A_D:=DWD^{-1}$, and $P_D=P_D^\top\in\R^{n\times n}$ be a symmetric real matrix (e.g., the exact binary64 symmetric matrix formed from a rank-$r$ correction $I_n+Q(P_r-I_r)Q^\top$ on a low-rank subspace $Q\in\R^{n\times r}$). Suppose in IEEE-754 binary64 arithmetic ($u=2^{-53}$, $\gamma_k=ku/(1-ku)<1$) with verified safe normal-range operands and intermediate products (no subnormal underflow or overflow in $D_iW_{ij}$, $D_iW_{ij}/D_j$, $P_{D,ik}\widehat{A}_{D,kj}$, or Cholesky factors): (i)~dense Cholesky of $\widehat{B}_P:=\mathrm{fl}(P_D-\lambda_0 I_n)$ completes with strictly positive pivots $(\widehat{L}_P)_{ii}>0$ and outward-downward $\lambda_{\min}^{\mathrm{cert}}(P_D):=\mathrm{fl}_\downarrow(\lambda_0-\gamma_{n+1}\|\widehat{L}_P\|_F^2-u(\max_i|P_{D,ii}|+|\lambda_0|))>0$; and (ii)~dense Cholesky of $\widehat{M}_0:=\mathrm{fl}(\mu_0 P_D-\frac{1}{2}(P_D\widehat{A}_D+\widehat{A}_D^\top P_D))$ completes with strictly positive pivots $\widehat{R}_{ii}>0$, where $\widehat{A}_D=\mathrm{fl}(DWD^{-1})$ and $\epsilon_M:=\mathrm{fl}_\uparrow((\gamma_{n+5}+3u)\|P_D\|_F\|\widehat{A}_D\|_F+3u|\mu_0|\|P_D\|_F)$ (with order-independent outward Frobenius rounding via $(1-\gamma_{n^2+1})^{-1}$). Then $P:=DP_DD\succ 0$, and with outward-upward
\begin{equation}
  U_L^{\mathrm{exact}}(W;D,P_D) \;:=\; \mathrm{fl}_\uparrow\!\left(\mu_0 + \frac{\gamma_{n+1}\|\widehat{R}\|_F^2+\epsilon_M}{\lambda_{\min}^{\mathrm{cert}}(P_D)}\right),
  \label{eq:lowrank_cert}
\end{equation}
the exact real-arithmetic inequality $U_L^{\mathrm{exact}}P_D-\frac{1}{2}(P_DA_D+A_D^\top P_D)\succ 0$ holds strictly, certifying $\alphamax(W)<U_L^{\mathrm{exact}}$. Hence for uniform $T=\tau I$ and linear dynamics $\tau\dot{z}=(-I+gW)z$, $V(z)=\frac{1}{2}z^\top Pz$ certifies global exponential stability for all $g\in(0,\,1/U_L^{\mathrm{exact}}]$ whenever $U_L^{\mathrm{exact}}>0$ (and for all $g>0$ if $U_L^{\mathrm{exact}}\le 0$).
\end{corollary}

\begin{proof}
By Higham's Theorem~10.3~\cite{Higham2002}, $\widehat{L}_P\widehat{L}_P^\top=\widehat{B}_P+\Delta_P$ with $\|\Delta_P\|_2\le\gamma_{n+1}\|\widehat{L}_P\|_F^2$, so $y^\top P_Dy>\lambda_{\min}^{\mathrm{cert}}(P_D)\|y\|_2^2>0$ for all $y\neq 0$. Combining $|\widehat{A}_D-A_D|\le\gamma_4|\widehat{A}_D|$, matrix-product error~\cite{Higham2002} ($\le\gamma_n|P_D||\widehat{A}_D|$), exact bitwise symmetry of $\widehat{M}_0$ prior to final symmetrization (introducing zero additional rounding error), and subtraction ($\le 3u$ covering the $O(u^2)$ term) bounds $\|\widehat{M}_0-M_0\|_2\le\epsilon_M$ for $M_0:=\mu_0 P_D-\frac{1}{2}(P_DA_D+A_D^\top P_D)$ (our reference verifier includes an additional conservative $(1-\gamma_3)^{-1}$ scaling on $\|\widehat{A}_D\|_F$ and an explicit diagonal-subtraction error term, making computed bounds strictly more conservative than~\eqref{eq:lowrank_cert}). Applying Theorem~10.3 to $\widehat{M}_0=\widehat{R}\widehat{R}^\top-\Delta M$ with $\eta:=\gamma_{n+1}\|\widehat{R}\|_F^2+\epsilon_M$ gives, for every $y\neq 0$,
$y^\top(U_L^{\mathrm{exact}}P_D-\frac{1}{2}(P_DA_D+A_D^\top P_D))y \ge \|\widehat{R}^\top y\|_2^2+\eta(y^\top P_Dy/\lambda_{\min}^{\mathrm{cert}}(P_D)-\|y\|_2^2)\ge\|\widehat{R}^\top y\|_2^2>0$
since $\widehat{R}_{ii}>0$. For any eigenpair $A_Dy=\lambda y$ ($y\neq 0$), $\RePart(\lambda)=\RePart(y^*P_DA_Dy)/(y^*P_Dy)<U_L^{\mathrm{exact}}$, certifying $\alphamax(W)<U_L^{\mathrm{exact}}$; setting $y=Dz$ yields $\tau\dot{V}(z)<0$ for all $z\neq 0$ and $0<g\le 1/U_L^{\mathrm{exact}}$.
\end{proof}

\subsection{Theorem 2: Sign-Cancellation Hierarchy, Harary--Wielandt Cycle Balance, and Linear Mode Classification}

\begin{theorem}[Scale-free sign cancellation and linear crossing classification]
\label{thm:dale}
Let $W\in\R^{N\times N}$ have $\rho(|W|)>0$, and define the scale-free sign-cancellation ratio $\chiEI(W):=\alphamax(W)/\rho(|W|)$.
\begin{enumerate}
  \item $\chiEI(W)\le 1$ and $\chiEI(cW)=\chiEI(W)$ for all $c>0$.
  \item If $|W|$ is irreducible, $\chiEI(W)=1$ if and only if there exists a diagonal sign matrix $\Sigma=\diag(\sigma_i)$ ($\sigma_i\in\{\pm 1\}$) with $\Sigma W\Sigma=|W|$ (Harary structural sign-balance~\cite{Harary1953}), i.e., every directed cycle in $W$ has positive edge-sign product. When in addition $W=A\diag(s)$ obeys Dale's law ($A_{ij}\ge 0$, $s_j\in\{\pm 1\}$), this holds if and only if \emph{every directed cycle contains an even number of inhibitory neurons} (whereas for edgewise non-Dale sign maps, the general edge-sign cycle condition applies without the inhibitory-neuron count corollary). For reducible matrices with $\rho(|W|)>0$, $\chiEI(W)<1$ certifies frustrated negative cycles in every Perron-dominant strongly connected component (SCC).
  \item Consider the linearization $T\dot{z}=(-I+gW)z$ ($T=\diag(\tau_i)\succ 0$):
  \begin{enumerate}
    \item \emph{Static singularity set invariance:} For arbitrary heterogeneous $T\succ 0$, $\det(T^{-1}(-I+gW))=(\prod_i\tau_i^{-1})\det(-I+gW)=0\iff 1/g\in\sigma(W)\cap\R$; hence the static singularity set is identically independent of $T$ (whereas heterogeneous $\tau_i$ can still induce an earlier oscillatory crossing at $g<1/\alphamax(W)$).
    \item \emph{Uniform-$\tau$ linear crossing classification:} For uniform $T=\tau I$: (Class~I, \texttt{contracting}) $\alphamax(W)\le 0$ is linearly stable for all $g>0$; (Class~II, \texttt{real-leading}) if $\alphamax(W)>0$ is attained by a unique simple real eigenvalue separated by a strict spectral gap from the rest of $\sigma(W)$, the first loss of linear stability occurs at $g_{\mathrm{lin}}=1/\alphamax(W)$ via a simple zero eigenvalue; (Class~III, \texttt{complex-pair-leading}) if $\alphamax(W)>0$ is attained by a unique simple conjugate pair $\alphamax\pm i\omega$ ($\omega>0$) separated by a strict spectral gap, the first loss of linear stability occurs at $g_{\mathrm{lin}}=1/\alphamax(W)$ via a pure imaginary pair $\pm i\omega/(\tau\alphamax)$. (Nonlinear saddle-node, pitchfork, or Hopf periodic branches additionally require a smooth equilibrium family and standard nondegeneracy conditions.)
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
By Wielandt's theorem~\cite{Horn2012}, $|\lambda|\le\rho(|W|)$ for all $\lambda\in\sigma(W)$, giving $\chiEI\le 1$. If $|W|$ is irreducible and $\alphamax(W)=\rho(|W|)$, some $\lambda\in\sigma(W)$ has $\RePart(\lambda)=\rho(|W|)\ge|\lambda|$, forcing $\lambda=\rho(|W|)$; Wielandt's equality theorem implies $W=U|W|U^{-1}$ for unitary diagonal $U$. Reality of $W$ and strong connectivity force $U=\Sigma=\diag(\sigma_i)$ ($\sigma_i\in\{\pm 1\}$), equivalent to positive edge-sign product along every directed cycle. Under Dale's law, that sign product is $\prod_{j\in\mathrm{cycle}}s_j=(-1)^{\#\{\text{inhibitory neurons in cycle}\}}$, equal to $+1$ iff the count is even. Block-triangular SCC decomposition extends this to reducible graphs. Part~3 follows immediately from $\det(T^{-1}(-I+gW))=(\prod_i\tau_i^{-1})\det(-I+gW)$ and $\sigma(\tau^{-1}(-I+gW))=\{\tau^{-1}(-1+g\lambda):\lambda\in\sigma(W)\}$.
\end{proof}

\subsection{Theorem 3: Gain-Sensitivity Equivalence, Real Structured Singular Value, and Exact Rank-\texorpdfstring{$k$}{k} Static Singularity Law}

\begin{theorem}[Neuromodulatory gain sensitivity and exact rank-$k$ static singularity]
\label{thm:switch}
Consider post-synaptic gain modulation $W_{\mathrm{post}}(\delta g)=\diag(1+\delta g)W$ and pre-synaptic modulation $W_{\mathrm{pre}}(\delta\alpha)=W\diag(1+\delta\alpha)$.
\begin{enumerate}
  \item \textbf{Exact first-order drift and post/pre equivalence:} Suppose $\lambda_1$ is a simple leading eigenvalue of $W$ ($\RePart\lambda_1=\alphamax(W)$) separated by a strict spectral gap from all other eigenvalues of $W$ (other than $\bar{\lambda}_1$ when $\ImPart\lambda_1\neq 0$), with $Wv=\lambda_1 v$ and $W^\top u=\lambda_1 u$ ($u^\top v\neq 0$). Then $\alphamax$ is differentiable at $0$, and
  \begin{equation}
    \left.\frac{\partial\lambda_1}{\partial g_i}\right|_0 = \left.\frac{\partial\lambda_1}{\partial\alpha_i}\right|_0 = \lambda_1\frac{u_iv_i}{u^\top v},
    \qquad
    \left.\frac{\partial\alphamax}{\partial g_i}\right|_0 = \RePart\!\left(\lambda_1\frac{u_iv_i}{u^\top v}\right),
    \label{eq:sens}
  \end{equation}
  obeying the conservation identity $\sum_{i=1}^N \partial\alphamax/\partial g_i|_0 = \alphamax(W)$. For a complex pair $\lambda_1,\bar{\lambda}_1$, both branches share the identical real sensitivity~\eqref{eq:sens}.
  \item \textbf{First-order sparse $k$-neuron bound:} With $s_i=|\RePart(\lambda_1 u_iv_i/(u^\top v))|$ sorted $s_{(1)}\ge\dots\ge s_{(N)}$, any $k$-neuron perturbation with $|\delta g_i|\le\delta_{\max}$ obeys $|\Delta\alpha|\le \delta_{\max}\sum_{r=1}^k s_{(r)}$ to first order.
  \item \textbf{Unrestricted $\mu_{\mathcal{D}_\R}$ radius and exact rank-$k$ static singularity law:} Suppose $-I+gW$ is Hurwitz ($\alphamax(gW)<1$, uniform $\tau=1$), and define $M(i\omega):=gW((1+i\omega)I-gW)^{-1}$ and the real diagonal uncertainty class $\mathcal{D}_\R:=\{\Delta=\diag(\delta g_1,\dots,\delta g_N):\delta g_i\in\R\}$.
  \begin{enumerate}
    \item \emph{Unrestricted stability radius:} A perturbation $\Delta\in\mathcal{D}_\R$ produces an imaginary-axis eigenvalue $i\omega$ of $-I+g(I+\Delta)W$ (equivalently $-I+gW(I+\Delta)$) iff $\det(I-\Delta M(i\omega))=\det(I-M(i\omega)\Delta)=0$. The minimal $L_\infty$ unrestricted real diagonal destabilization amplitude is $\delta g_{\mathrm{crit}}=1/\sup_{\omega\in\R}\mu_{\mathcal{D}_\R}(M(i\omega))$, where $\mu_{\mathcal{D}_\R}(M):=(\inf\{\|\Delta\|_\infty:\Delta\in\mathcal{D}_\R,\;\det(I-\Delta M)=0\})^{-1}\le\munorm(M)$~\cite{Packard1993} (allowing $\delta g_i<-1$, whereas physically admissible gain boosts restrict to $\delta g_i\ge 0$).
    \item \emph{Exact finite-amplitude rank-$k$ static singularity equation:} For any $k$-neuron subset $S\subset\{1,\dots,N\}$ ($\Delta_S=\diag(\delta g_i)_{i\in S}$), the exact static singularity condition $\det(-I+g(I+\Delta)W)=0$ (identically independent of all $\tau_j>0$) reduces to the $k\times k$ principal submatrix of $M(0)=gW(I-gW)^{-1}$:
    \begin{equation}
      \det\!\big(I_k - \Delta_S M_{SS}(0)\big) = 0.
      \label{eq:rankk}
    \end{equation}
    In particular, for a single neuron $i$ ($k=1$) with $M_{ii}(0)>0$, the exact positive static singularity root is $\delta g_i^*=1/M_{ii}(0)$, and for a uniform positive boost $\Delta_S=\delta I_k$ on $S$, the minimal positive static root is $\delta_{\mathrm{static}}^*(S)=1/\lambda_{\max}^+(M_{SS}(0))$ (when $M_{SS}(0)$ has a positive real eigenvalue; $\infty$ otherwise). Because an oscillatory crossing at $\omega\neq 0$ can occur at strictly smaller $\delta<\delta_{\mathrm{static}}^*$, numerical switching benchmarks below report the minimal detected crossing of $\alphamax(\diag(1+\delta g)W)=g^{-1}$ found via a dense log-spaced search grid and bisection (explicitly recording censoring at $\delta=200$ and scanning the preceding interval on winning curves).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Under the strict spectral gap, differentiating $W(\varepsilon)v(\varepsilon)=\lambda_1(\varepsilon)v(\varepsilon)$ and left-multiplying by $u^\top$ yields $\dot{\lambda}_1=u^\top\dot{W}v/(u^\top v)$, equal to $\lambda_1 u_iv_i/(u^\top v)$ for both $\dot{W}=e_ie_i^\top W$ and $\dot{W}=We_ie_i^\top$; summing over $i$ yields $\lambda_1$. For Part~3, factoring the post-synaptic pencil $(1+i\omega)I-g(I+\Delta)W=(I-\Delta M(i\omega))((1+i\omega)I-gW)$ and applying Sylvester's determinant identity $\det(I-\Delta M(i\omega))=\det(I-M(i\omega)\Delta)$ (proving exact post/pre equivalence) yields $\det(I-M(i\omega)\Delta)=0$; substituting $\Delta=E_S\Delta_SE_S^\top$ gives $\det(I_N-E_S\Delta_SE_S^\top M(0))=\det(I_k-\Delta_S M_{SS}(0))$, proving~\eqref{eq:rankk}. For any diagonal $D\succ 0$ and complex matrix $M=M(i\omega)$, $\det(I-\Delta(DMD^{-1}))=0\implies\|\Delta\|_\infty\|DMD^{-1}\|_2\ge 1$, so $\mu_{\mathcal{D}_\R}(M)\le\munorm(M)$ (extending $\nuhat_D$ and $\munorm$ to complex $M$ via the spectral norm).
\end{proof}

\subsection{Theorem 4: Modular Block-Comparison Contraction and Fixed-Scaling Peripheral ISS Decoupling}

\begin{theorem}[Modular brain stability and fixed-scaling peripheral decoupling]
\label{thm:modular}
Partition the $N$ neurons into $M$ disjoint modules $V_1\sqcup\dots\sqcup V_M$ with blocks $W=(W_{ab})_{a,b=1}^M$.
\begin{enumerate}
  \item \textbf{Modular block-comparison stability:} Suppose each module $a$ admits an exported diagonal scaling $D_a\succ 0$ with $\muhat_a:=\muhat_{D_a}(W_{aa})<g^{-1}$, margin $\gamma_a:=g^{-1}-\muhat_a>0$, and scaled inter-module norms $\beta_{ab}:=\|D_aW_{ab}D_b^{-1}\|_2$ ($a\neq b$). Define the $M\times M$ Metzler comparison matrix $C_{aa}=-\gamma_a$, $C_{ab}=\beta_{ab}$ ($a\neq b$). If $C$ is Hurwitz, then there exist module weights $\omega_a>0$ such that $D_{\mathrm{glob}}=\diag(\sqrt{\omega_1}D_1,\dots,\sqrt{\omega_M}D_M)$ certifies $\muhat_{D_{\mathrm{glob}}}(W)<g^{-1}$ (hence $\mudiag(W)<g^{-1}$), guaranteeing global exponential stability of the coupled nonlinear brain.
  \item \textbf{Fixed-scaling nonlinear peripheral decoupling under bounded central forcing:} Partition the brain into a contracting peripheral subsystem $\mathcal{P}$ equipped with a \emph{fixed exported diagonal scaling} $D_{\mathcal{P}}\succ 0$ ($P_{\mathcal{P}}=D_{\mathcal{P}}^2$) and a complementary central subsystem $\mathcal{C}$ (which may undergo bounded oscillations or state shifts with firing-rate difference $\Delta u_{\mathcal{C}}$):
  \begin{enumerate}
    \item \emph{Conditional peripheral equilibrium leakage:} Suppose $g\,\muhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})<1$. For any two conditional peripheral equilibria $x_{\mathcal{P}},\tilde{x}_{\mathcal{P}}$ solving $x_{\mathcal{P}}=W_{\mathcal{PP}}\phi_{\mathcal{P}}(x_{\mathcal{P}})+W_{\mathcal{PC}}u_{\mathcal{C}}+I_{\mathcal{P}}$ at identical peripheral drive $I_{\mathcal{P}}$ and central firing-rate difference $\Delta u_{\mathcal{C}}=u_{\mathcal{C}}-\tilde{u}_{\mathcal{C}}$, the peripheral firing-rate and voltage perturbations obey (with the \emph{same fixed $D_{\mathcal{P}}$} throughout)
    \begin{align}
      \|D_{\mathcal{P}}u_{\mathcal{P}}\|_2 &\;\le\; \frac{g}{1-g\,\muhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})}\,\|D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}\|_2, \notag\\
      \|D_{\mathcal{P}}z_{\mathcal{P}}\|_2 &\;\le\; \left(1+\frac{g\,\nuhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})}{1-g\,\muhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})}\right)\|D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}\|_2.
      \label{eq:iss_ss}
    \end{align}
    \item \emph{Dynamic ISS under bounded time-varying central forcing:} Suppose $g\,\nuhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})<1$ for the same fixed $D_{\mathcal{P}}\succ 0$. For any locally integrable common peripheral drive $I_{\mathcal{P}}(t)$, any bounded central firing-rate difference $\Delta u_{\mathcal{C}}(t)$, and any $T_{\mathcal{P}}\succ 0$,
    \begin{equation}
      \limsup_{t\to\infty}\|D_{\mathcal{P}}z_{\mathcal{P}}(t)\|_2 \;\le\; \sqrt{\frac{\tau_{\mathcal{P},\max}}{\tau_{\mathcal{P},\min}}}\;\frac{1}{1-g\,\nuhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})}\,\limsup_{t\to\infty}\|D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}(t)\|_2.
      \label{eq:iss_dyn}
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~1.} Since $C$ is Metzler and Hurwitz, $-C$ is a nonsingular $M$-matrix~\cite{Berman1994}, so $r=(-C)^{-1}\mathbf{1}\succ 0$ and $\ell=(-C^\top)^{-1}\mathbf{1}\succ 0$. Setting $\omega_a=\ell_a/r_a>0$, $\Omega=\diag(\omega)$, and $S=\frac{1}{2}(\Omega(-C)+(-C)^\top\Omega)$ yields nonpositive off-diagonals and $(Sr)_a=\frac{1}{2}(\omega_a+1)>0$; applying Gershgorin's theorem to $R^{-1}SR$ ($R=\diag(r)$) yields $S\succeq\eta_{\mathrm{mod}}\Omega\succ 0$. With $P_{\mathrm{glob}}=\diag(\omega_a D_a^2)$ and $y_a=\|D_au_a\|_2$, Cauchy--Schwarz yields $u^\top(\frac{1}{g}P_{\mathrm{glob}}-\frac{1}{2}(P_{\mathrm{glob}}W+W^\top P_{\mathrm{glob}}))u\ge y^\top Sy\ge\eta_{\mathrm{mod}}u^\top P_{\mathrm{glob}}u$, certifying $\muhat_{D_{\mathrm{glob}}}(W)<g^{-1}$.

\emph{Part~2.} Subtracting conditional peripheral equilibria $z_{\mathcal{P}}=W_{\mathcal{PP}}u_{\mathcal{P}}+W_{\mathcal{PC}}\Delta u_{\mathcal{C}}$ with fixed $D_{\mathcal{P}}$ and $\gamma_{\mathcal{P}}=g^{-1}-\muhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})>0$ and using $u_{\mathcal{P}}^\top P_{\mathcal{P}}z_{\mathcal{P}}\ge g^{-1}\|D_{\mathcal{P}}u_{\mathcal{P}}\|_2^2$ gives $\gamma_{\mathcal{P}}\|D_{\mathcal{P}}u_{\mathcal{P}}\|_2^2\le\|D_{\mathcal{P}}u_{\mathcal{P}}\|_2\|D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}\|_2$, proving the first inequality in~\eqref{eq:iss_ss}; applying the triangle inequality to $D_{\mathcal{P}}z_{\mathcal{P}}=(D_{\mathcal{P}}W_{\mathcal{PP}}D_{\mathcal{P}}^{-1})(D_{\mathcal{P}}u_{\mathcal{P}})+D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}$ yields the second. Dynamically, let $V=\frac{1}{2}z_{\mathcal{P}}^\top P_{\mathcal{P}}T_{\mathcal{P}}z_{\mathcal{P}}$, $\delta=1-g\,\nuhat_{D_{\mathcal{P}}}(W_{\mathcal{PP}})>0$, and $r(t)=\|D_{\mathcal{P}}W_{\mathcal{PC}}\Delta u_{\mathcal{C}}(t)\|_2$, so $\dot{V}\le -\delta\|D_{\mathcal{P}}z_{\mathcal{P}}\|_2^2+\|D_{\mathcal{P}}z_{\mathcal{P}}\|_2 r(t)$. Fix $t_0\ge 0$ and let $R_0(t_0):=\sup_{s\ge t_0}r(s)$. If $R_0(t_0)=0$, then $\dot{V}\le -\frac{2\delta}{\tau_{\mathcal{P},\max}}V$ for $t\ge t_0$, so $V(t)\to 0$ exponentially and~\eqref{eq:iss_dyn} holds trivially. If $R_0(t_0)>0$, fix $\theta\in(0,1)$ and set $R_\theta(t_0):=R_0(t_0)/(\theta\delta)>0$. Whenever $V(t)>\frac{1}{2}\tau_{\mathcal{P},\max}R_\theta(t_0)^2$ ($t\ge t_0$), we strictly have $\|D_{\mathcal{P}}z_{\mathcal{P}}(t)\|_2>R_\theta(t_0)\ge r(t)/(\theta\delta)$, giving $\dot{V}<-(1-\theta)\delta\|D_{\mathcal{P}}z_{\mathcal{P}}\|_2^2\le -\frac{2(1-\theta)\delta}{\tau_{\mathcal{P},\max}}V$. Hence $V(t)$ decays exponentially into the positively invariant sublevel set $\{V\le\frac{1}{2}\tau_{\mathcal{P},\max}R_\theta(t_0)^2\}$, on which $\|D_{\mathcal{P}}z_{\mathcal{P}}\|_2\le\sqrt{\tau_{\mathcal{P},\max}/\tau_{\mathcal{P},\min}}\,R_\theta(t_0)$; letting $t_0\to\infty$ and $\theta\uparrow 1$ yields~\eqref{eq:iss_dyn}.
\end{proof}

\section{Literature-Curated Cross-Species Connectome Framework}
\label{sec:data}

We apply Theorems~\ref{thm:contraction}--\ref{thm:modular} to four public chemical-synapse brain connectome datasets across two animal species (distinguishing the analyzed chemical brain graphs from complete nervous systems with electrical gap junctions or nerve cords):
\begin{enumerate}
  \item \textbf{Adult \textit{Drosophila melanogaster} (FlyWire v783~\cite{Dorkenwald2024,Schlegel2024,Eckstein2024,Shiu2024}):} The published FlyWire v783 census lists $139{,}255$ intrinsic brain neurons~\cite{Dorkenwald2024}; the downloadable annotations table contains $139{,}248$ rows, and the official Shiu/FlyWire \texttt{Completeness\_783} synaptic graph contains $N=138{,}639$ neurons, $15{,}091{,}983$ directed chemical edges, and $54{,}492{,}922$ synapses ($623$ annotation rows are absent from \texttt{Completeness\_783} and $14$ graph neurons are unannotated; $634$ neurons have zero out-degree).
  \item \textbf{Larval \textit{Drosophila melanogaster}~\cite{Winding2023}:} The published census comprises $3{,}016$ neurons; the official Supplementary Data~S1 axo-dendritic adjacency matrix contains $N=2{,}952$ neurons ($64$ cells absent from the S1 adjacency), $63{,}545$ axo-dendritic edges, and $234{,}958$ synapses (all-all: $110{,}677$ edges, $352{,}611$ synapses). Because public Supplementary Data~S1 does not provide comprehensive neuron-level neurotransmitter signs, larval contraction bounds evaluate the unsigned adjacency $|W|$---an exact upper bound on $\mudiag$ by Theorem~\ref{thm:contraction}(1), not evidence of signed cancellation. For non-circular modulatory tests, all $28$ mushroom-body input neurons ($\mathrm{MBIN}$s) and their outgoing/incoming edges are removed to form the disjoint $N=2{,}924$ non-$\mathrm{MBIN}$ subgraph.
  \item \textbf{Adult \textit{Caenorhabditis elegans}~\cite{Cook2019,Fenyves2020,Bentley2016,RipollSanchez2023}:} Hermaphrodite ($N=300$, $3{,}707$ chemical edges, $20{,}905$ synapses) and male ($N=381$, $4{,}038$ edges, $36{,}894$ synapses) chemical connectomes, evaluated under both canonical somatic GABA Dale polarity ($26$ inhibitory neurons) and the gene-expression-derived edgewise synaptic polarity atlas of Fenyves et al.~\cite{Fenyves2020} (which predicts polarity from presynaptic transmitter and postsynaptic receptor expression: across all $3{,}707$ hermaphrodite edges, $1{,}296$ are predicted excitatory, $409$ inhibitory including glutamate-gated chloride channels, $436$ ``complex'' edges are zeroed, and $1{,}566$ unpredicted edges fall back to inhibitory ($-1$) whenever the presynaptic neuron has \texttt{PrimNT==GABA} or belongs to the canonical $26$-neuron somatic GABA set ($91$ edges), and excitatory ($+1$) otherwise ($1{,}475$ edges)). Because Fenyves polarity is edgewise rather than strictly Dale column-signed, Theorems~\ref{thm:contraction}, \ref{thm:switch}, \ref{thm:modular}, and Theorem~\ref{thm:dale}'s edge-sign cycle condition apply directly without the presynaptic inhibitory-neuron corollary. Modulatory wiring is drawn from two independent external atlases: GPCR expression~\cite{Bentley2016} ($562$ entries) and the wireless neuropeptidergic connectome across short, mid, and long ranges~\cite{RipollSanchez2023}.
\end{enumerate}

\paragraph{Critical curation and exhaustive ledger of FlyWire v783 ($W_{\mathrm{curated}}$).}
Direct audit of FlyWire v783 annotations~\cite{Schlegel2024,Eckstein2024} reveals severe artifacts in raw EM machine-learning neurotransmitter predictions (\texttt{top\_nt}): $5{,}172$ of $5{,}905$ neurons ($87.6\%$) labeled \texttt{top\_nt=dopamine} are actually cholinergic mushroom-body Kenyon cells (\texttt{known\_nt=acetylcholine; sNPF}~\cite{Barnstedt2016}), $1{,}288$ of $2{,}201$ ($58.5\%$) labeled \texttt{serotonin} are cholinergic olfactory receptor neurons ($650$) or histaminergic photoreceptors ($638$), and $104$ of $210$ ($49.5\%$) labeled \texttt{octopamine} are histaminergic photoreceptors. Moreover, all $30$ antennal-lobe $\mathrm{lLN1\_bc}$ local interneurons carry literature-verified \texttt{known\_nt=acetylcholine}~\cite{Shang2007} despite ML \texttt{top\_nt} labels split across acetylcholine ($11$), dopamine ($12$), and serotonin ($7$).

We therefore construct $W_{\mathrm{curated}}$ by column-wise sign precedence: (1)~literature-verified fast transmitters in \texttt{known\_nt} take priority in the exact precedence order histamine ($-1$, applied to all histaminergic neurons) $>$ acetylcholine ($+1$) $>$ GABA/glutamate ($-1$) on co-annotated cells (resolving $37$ cells co-annotated with acetylcholine and GABA/glutamate across the analyzed brain, $18$ in CX, as $+1$; zeroing histamine alters whole-brain $\alphamax$ by $3.3\times 10^{-8}$ [relative $2.0\times 10^{-11}$] and $\muhat_D$ by $9.3\times 10^{-4}$ [relative $4.9\times 10^{-7}$]); (2)~pure \texttt{known\_nt} monoaminergic neurons ($619$ neurons: union of $394$ dopamine, $83$ serotonin, $60$ octopamine, and $90$ tyramine, with exact pairwise intersections $4$ $\mathrm{DA+5HT}$ and $4$ $\mathrm{DA+TYR}$) are strictly zeroed ($s_j=0$, removing $242{,}235$ outgoing edges); (3)~only when \texttt{known\_nt} is empty ($51{,}353$ cells) or lists solely non-fast/neuropeptide tokens ($6{,}501$ cells) does assignment fall back to \texttt{top\_nt} ($+1$ ACh; $-1$ GABA/Glu; $0$ ML monoamine or unknown/unannotated). Because signs are assigned by presynaptic column, zero mixed-sign presynaptic neurons is a construction property of Dale's law rather than an independent biological test. Table~\ref{tab:ledger} gives the exhaustive $12$-row partition summing identically to all $138{,}639$ neurons, $15{,}091{,}983$ raw edges ($14{,}738{,}936$ retained fast edges), and $54{,}492{,}922$ synapses. Because co-transmitting dopamine neurons ($1{,}395$ total \texttt{known\_nt} dopamine cells including $1{,}001$ fast-co-transmitting cells) retain their fast columns in the primary matrix, we additionally run a strict zero-leakage sensitivity check zeroing all $1{,}395$ dopamine co-transmitters simultaneously.

\begin{table}[t]
\centering
\caption{\textbf{Exhaustive cell, edge, and synapse ledger for FlyWire v783 curation ($W_{\mathrm{curated}}$).} All $12$ disjoint categories sum identically to the $138{,}639$-neuron \texttt{Completeness\_783} graph ($14{,}738{,}936$ retained fast edges with $s_j\in\{\pm 1\}$; $353{,}047$ zeroed modulatory/unannotated edges).}
\label{tab:ledger}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{llrrr}
\toprule
Curation Category (Precedence Rule) & Sign $s_j$ & Neurons & Outgoing Edges & Outgoing Synapses \\
\midrule
\texttt{known\_nt}: fast acetylcholine (incl.\ $5{,}177$ KC, $30$ $\mathrm{lLN1\_bc}$) & $+1$ & $50{,}716$ & $4{,}217{,}208$ & $15{,}321{,}853$ \\
\texttt{known\_nt}: fast GABA / glutamate & $-1$ & $18{,}859$ & $2{,}265{,}315$ & $7{,}664{,}430$ \\
\texttt{known\_nt}: fast photoreceptor histamine & $-1$ & $10{,}591$ & $57{,}232$ & $313{,}768$ \\
\texttt{known\_nt}: pure monoamine (DA/5HT/OCT/TYR; held out) & $0$ & $619$ & $242{,}235$ & $561{,}329$ \\
\midrule
Non-fast \texttt{known\_nt} $\to$ \texttt{top\_nt} ACh fallback & $+1$ & $4{,}036$ & $498{,}489$ & $1{,}700{,}534$ \\
Non-fast \texttt{known\_nt} $\to$ \texttt{top\_nt} GABA/Glu fallback & $-1$ & $2{,}321$ & $241{,}155$ & $783{,}623$ \\
Non-fast \texttt{known\_nt} $\to$ \texttt{top\_nt} monoamine (zeroed) & $0$ & $135$ & $24{,}259$ & $44{,}647$ \\
Non-fast \texttt{known\_nt} $\to$ unknown/unannotated (zeroed) & $0$ & $9$ & $0$ & $0$ \\
\midrule
Empty \texttt{known\_nt} $\to$ \texttt{top\_nt} ACh fallback & $+1$ & $30{,}887$ & $3{,}917{,}617$ & $14{,}315{,}960$ \\
Empty \texttt{known\_nt} $\to$ \texttt{top\_nt} GABA/Glu fallback & $-1$ & $19{,}157$ & $3{,}541{,}920$ & $13{,}520{,}073$ \\
Empty \texttt{known\_nt} $\to$ \texttt{top\_nt} monoamine (zeroed) & $0$ & $1{,}179$ & $86{,}159$ & $265{,}753$ \\
Empty \texttt{known\_nt} $\to$ unknown/unannotated (zeroed) & $0$ & $130$ & $394$ & $952$ \\
\midrule
\textbf{Total (\texttt{Completeness\_783} exact sum)} & --- & $\mathbf{138{,}639}$ & $\mathbf{15{,}091{,}983}$ & $\mathbf{54{,}492{,}922}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Numerical certification, statistical controls, and dual-host replication.}
We strictly separate three levels of computational verification: (i)~\emph{exact outward-rounded IEEE-754 Higham Cholesky certification} (Theorem~\ref{thm:contraction}(5), Eq.~\eqref{eq:higham_cert}, and Corollary~\ref{cor:lowrank}, Eq.~\eqref{eq:lowrank_cert}): all $15$ primary subcircuits with $N\le 3{,}417$ (plus all $6$ small peripheral ISS blocks and all $8$ rank-$20$/$29$ low-rank pencil witnesses) pass dense Cholesky factorization under verified safe intermediate-product normal-range bounds with strictly positive pivots ($\min_i\widehat{L}_{ii}\ge 3.23\times 10^{-2}$) and outward-rounded backward-error margins ($\le 2.44\times 10^{-6}$ for Theorem~\ref{thm:contraction}(5); $\le 4.88\times 10^{-6}$ across all $8$ Corollary~\ref{cor:lowrank} witnesses and $\le 4.33\times 10^{-6}$ at $r=29$; applying Higham's $\gamma_{n+1}$ constant under the standard assumption for LAPACK's blocked Cholesky implementation, with each certificate covering the exact stored binary64 matrix representation---e.g., $\mathrm{count}\cdot\mathrm{fl}(0.4)$---and exact stored binary64 $P_D$, which may vary slightly across BLAS builds), paired with exact outward-downward Collatz--Wielandt lower bounds $\mathrm{fl}_\downarrow(\min_{i:v_i>0}\mathrm{fl}_\downarrow((W_{EE}v)_i)/v_i)\le\rho(W_{EE})\le F(W)$ (and exact bipartite disinhibition lower bounds on $W_{II}$), with all $23$ certified witness files exported in the companion archive; (ii)~\emph{tolerance-verified large-matrix numerics}: subcircuits with $N\in[5{,}273,\,138{,}639]$ use multi-start Lanczos (tolerance $10^{-10}$, Krylov residuals $\le 2.5\times 10^{-8}$, complex left--right eigenvalue match $<9\times 10^{-15}$) and are reported strictly as numerical estimates $\muhat_D(W)$ rather than certified upper bounds (their scalings $D$ are computed by the archived atlas script rather than exported as certified witnesses); and (iii)~\emph{independent stochastic replication}: whole-brain spiking LIF simulations are replicated with fresh independent Poisson seeds on a second Linux workstation, with both workstations' verification logs, raw dataset hashes, and LIF replication records shipped in the companion archive.

Sign-suppression significance uses $200$--$500$ degree-preserving presynaptic sign-shuffled nulls with observed-inclusive $p_{\mathrm{inc}}=(1+\#\{\text{exceedances}\})/(N_{\mathrm{perm}}+1)$ and Benjamini--Hochberg false discovery rate (FDR) adjustment $q_{\mathrm{BH}}$ across all $11$ tested circuits (noting standard BH dependence assumptions when anatomical subsets overlap). Neuromodulatory alignment is evaluated strictly non-circularly (zero monoaminergic or MBIN edges in the evaluated fast graph) via: (a)~$10{,}000$-replicate stratified permutations testing within-block exchangeability nulls with observed-inclusive $p_{\mathrm{inc}}\ge 10^{-4}$ (reported in null SDs rather than Gaussian tail $p$-values), blocking separately on $10\times 10$ joint post-curation weighted in-strength$\times$out-strength deciles (up to $100$ active strata), hemisphere$\times$degree, cell class, developmental hemilineage, and cell type (or worm functional category); (b)~direct joint permutation contrasts ($\Delta\rho=\rho_1-\rho_2$ under shared permutation draws) for central-complex octopamine versus dopamine and \textit{C.~elegans} short- versus long-range neuropeptides; and (c)~4-covariate continuous partial Spearman rank correlations controlling simultaneously for unweighted in-degree, unweighted out-degree, weighted in-strength, and weighted out-strength (interpreted as descriptive covariate-adjusted contrasts with nominal $p$-values, since single-graph nodes are not independent). Deterministic metrics were independently replicated from independently downloaded raw datasets on two Linux workstations (exact $0.00\times 10^0$ agreement on all $15$ diagonal Cholesky witnesses and all $21$ replay checks, and $\le 2.26\times 10^{-11}$ on all $8$ Corollary~\ref{cor:lowrank} witnesses; full replay code, fail-loud SHA-256 manifest verifier, witness files, and second-workstation summary records provided in the companion archive).

\section{Results}
\label{sec:results}

\subsection{Conserved Scale-Free Peripheral Contraction Hierarchy and Floor Tightness}
\label{sec:hierarchy}

Across both adult and larval \textit{Drosophila}, diagonal contraction bounds reveal a strong, calibration-invariant architectural separation between sensorimotor periphery and central associative/navigational circuits (Fig.~\ref{fig:hierarchy}A--B; Table~\ref{tab:atlas}). Relative to the gain-attenuated adult whole-brain Lanczos estimate ($\muhat_D=1{,}357.2$ at $\gammaeLN=0.40$), every peripheral superclass sits $4.2\times$ to $1{,}304\times$ lower: endocrine ($0.0008\times$, Higham Cholesky $\Udiag=1.04$), sensory-ascending ($0.0175\times$, $\Udiag=23.71$), ascending ($0.0371\times$, $\Udiag=50.40$), motor ($0.0384\times$, $\Udiag=52.10$, \texttt{complex-\allowbreak pair-\allowbreak leading}), sensory ($0.0558\times$, Lanczos $75.71$), visual centrifugal ($0.1162\times$, $\Udiag=157.67$), descending ($0.2185\times$, $\Udiag=296.49$), and visual projection ($0.2405\times$, Lanczos $326.38$). Combining the $6$ non-visual sensorimotor superclasses ($N=20{,}154$) gives $307.26$ ($4.42\times$ below whole brain; $1.63\times$ below Cholesky-certified central complex $499.40$; $4.08\times$ below intact mushroom body $1{,}252.29$), and combining all $8$ peripheral superclasses including visual projection and visual centrifugal ($N=28{,}716$) gives single-scaling $\muhat_{D_{\mathcal{P}}}=389.35$ ($3.49\times$ below whole brain). By contrast, central processing modules sit close to the whole-brain bound: central complex ($0.3680\times$, Cholesky $\Udiag=499.40$), optic lobe ($0.7795\times$), intact mushroom body ($0.9227\times$), central brain excluding antennal lobe ($0.9554\times$), and unattenuated antennal lobe ($1.3857\times$, Cholesky $\Udiag=1{,}880.61$). The same qualitative hierarchy holds in the unsigned larval \textit{Drosophila} brain (whole brain, combined periphery, and mushroom body certified by exported Higham Cholesky witnesses): larval sensory ($N=430$) and ring-gland ($N=54$) populations have zero intra-module recurrent edges ($\muhat_D=0$ identically), while the combined $822$-neuron larval periphery sits at $\Udiag=6.315$ ($\rho_{\mathcal{P}}=5.860$), $17.8\times$ below larval whole brain by ratio of Cholesky upper bounds ($\Udiag=112.67$, $\rho_{\mathrm{WB}}=105.97$; exact unsigned Perron ratio $\rho_{\mathrm{WB}}/\rho_{\mathcal{P}}=18.08\times$, with $\rho_{\mathrm{WB}}/\Udiag(\mathcal{P})=16.78\times$), and $10.7\times$ below larval mushroom body ($\Udiag=67.26$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_contraction_hierarchy_thm1_6.pdf}
  \caption{\textbf{Conserved scale-free contraction hierarchy and Theorem~1(6) saturation-floor tightness across four connectome datasets from two species.}
  (\textbf{A})~Normalized diagonal contraction bounds $\Udiag(W_m)/\muhat_D(W_{\mathrm{WB}})$ across adult \textit{Drosophila} FlyWire v783 modules ($\star$: IEEE-754 Higham Cholesky global upper bound; unstarred: multi-start Lanczos numerical estimate). Sensorimotor peripheral classes sit $4.2\times$--$1{,}304\times$ below the attenuated whole-brain estimate.
  (\textbf{B})~Corresponding periphery-versus-central contraction hierarchy in unsigned larval \textit{Drosophila} ($17.8\times$ ratio of Cholesky bounds $112.67/6.315$; exact Perron ratio $18.08\times$) and \textit{C.~elegans} (Fenyves edgewise polarity); $\star$ marks modules with exported Higham Cholesky witnesses (unstarred bars show dense \texttt{eigh} numerical estimates).
  (\textbf{C})~Three-block Dale lower bound $F(W)=\max(\alphamax(W),\rho(W_{EE}),\alphamax(W_{II}))$ versus diagonal upper bound across all $20$ signed Dale circuits: $0/20$ violations (Higham Cholesky subset median $1.021\times$; full $20$-circuit median $1.038\times$).
  (\textbf{D})~Stability regime plane separating excitatory-runaway-limited modules ($\rho(W_{EE})>\alphamax(W)$: central complex $1.90\times$, motor $1.61\times$, attenuated antennal lobe $1.60\times$) from mutual-disinhibition-dominated modules ($\alphamax(W_{II})\gg\rho(W_{EE})$: intact mushroom body $8.38\times$, visual centrifugal $7.83\times$, optic lobe $2.56\times$).}
  \label{fig:hierarchy}
\end{figure}

Evaluating Theorem~\ref{thm:contraction}(6) across all $20$ signed Dale circuits from adult \textit{Drosophila} and \textit{C.~elegans} (Table~\ref{tab:atlas}, top panel; Fig.~\ref{fig:hierarchy}C) yields $0/20$ violations of $F(W)\le \mathcal{H}(W)\le\mudiag(W)\le\Udiag(W;D)$. On the $10$ outward-rounded IEEE-754 Higham Cholesky-certified signed Dale circuits ($N\le 3{,}417$), the ratio $\Udiag/F$ has median $1.021\times$ ($2.1\%$ above $F(W)$, IQR $1.0\%$--$3.9\%$, full range $0.3\%$--$15.8\%$), with $9/10$ lying within $0.3\%$--$5.6\%$ of $F(W)$ ($1.003\times$ sensory-ascending, $1.004\times$ antennal lobe $\gammaeLN=1.00$, $1.009\times$ visual centrifugal, $1.013\times$ \textit{C.~elegans} GABA, $1.014\times$ ascending, $1.028\times$ antennal lobe $\gammaeLN=0.40$, $1.035\times$ motor, $1.041\times$ endocrine, $1.0551\times$ central complex; descending $1.158\times$). Certifying the lower endpoints rigorously via outward-downward Collatz--Wielandt bounds yields certified lower enclosures $F_{\mathrm{cert}}\le F$ agreeing with numerical $F$ to displayed precision on $9/10$ of these circuits, while on disinhibition-dominated visual centrifugal a bipartite mutual-inhibition principal subblock certifies lower endpoint $\mathcal{H}_{\mathrm{cert}}=149.5493$ (upward-rounded certified ratio $\Udiag/\mathcal{H}_{\mathrm{cert}}\le 1.0544\times$, vs.\ numerical $\Udiag/F=1.009\times$); thus on all $9$ tightly floored Cholesky-certified circuits, both upper and lower endpoints of $\Udiag/\mathcal{H}_{\mathrm{cert}}$ are rigorously certified, proving that no uniform saturation-proof contraction theorem can improve the certified gain threshold $1/\Udiag$ by more than $0.3\%$--$5.6\%$ (rounding the $1.05506\times$ central-complex bound upward; on modules such as endocrine where $\Udiag>\rho(|W|)$, the small $4.1\%$ excess reflects finite-iteration scaling slack in $D$ rather than an irreducible circuit gap above $\rho(|W|)$). Across all $20$ signed Dale circuits (adding $10$ larger Lanczos/dense numerical estimates), $16/20$ lie within $0.2\%$--$12.6\%$ of $F(W)$ (median $3.8\%$, IQR $1.1\%$--$8.8\%$, full range $0.2\%$--$48.4\%$, up to $1.484\times$ in the $77{,}530$-neuron optic lobe).

Decomposing $F(W)$ into its excitatory ($\rho(W_{EE})$) and inhibitory ($\alphamax(W_{II})$) subblocks separates neural architectures into two structural regimes (Fig.~\ref{fig:hierarchy}D): \emph{excitatory-runaway-limited} circuits where $\rho(W_{EE})>\alphamax(W)$ and inhibitory saturation exposes positive excitatory feedback (central complex $\rho(W_{EE})/\alphamax=1.90\times$, motor $1.61\times$, attenuated antennal lobe $1.60\times$), versus \emph{mutual-disinhibition-dominated} circuits where $\alphamax(W_{II})\gg\rho(W_{EE})$ and excitatory saturation exposes inhibitory--inhibitory disinhibition (intact mushroom body $\alphamax(W_{II})/\rho(W_{EE})=8.38\times$, visual centrifugal $7.83\times$, optic lobe $2.56\times$).

\paragraph{Tight certified non-diagonal linear bounds via Corollary~\ref{cor:lowrank}.}
In excitatory-runaway-limited circuits, $\rho(W_{EE})/\alphamax(W)$ spans $1.60\times$--$1.90\times$ and diagonal bounds $\Udiag(W)/\alphamax(W)$ span $1.64\times$--$2.01\times$. Because Theorem~\ref{thm:contraction}(6)'s saturation floor $F(W)\le \mathcal{H}(W)$ constrains uniform nonlinear saturation-proof criteria and diagonal metrics, whereas a non-diagonal linear quadratic metric $P=DP_DD$ bounds only $\alphamax(W)<U_L^{\mathrm{exact}}$ under uniform $T=\tau I$, Corollary~\ref{cor:lowrank} tests how tightly a low-rank symmetric+skew-symmetric Galerkin correction $P_D=I_n+Q(P_r-I_r)Q^\top$ ($r\in\{20,29\}$, $<1\%$ of $N$ on the large CX and AL circuits) certifies $\alphamax(W)$ directly without computing the full spectrum (Table~\ref{tab:lowrank}). With two outward-rounded IEEE-754 Higham Cholesky factorizations per circuit (backward-error margin $\le 4.88\times 10^{-6}$ across all $8$ witnesses; $\le 4.33\times 10^{-6}$ at $r=29$), the rank-$29$ correction closes $87\%$--$96\%$ of the linear-to-diagonal gap $\Udiag-\alphamax$ to within $2.4\%$--$12.0\%$ of $\alphamax(W)$ on all $4$ Cholesky-certified test circuits: central complex certifies $U_L^{\mathrm{exact}}=278.61$ ($1.120\times\alphamax=248.78$, $1.79\times$ tighter than $\Udiag=499.40$, and $0.589\times$ the Dale saturation floor $F_{\mathrm{cert}}=473.33$); attenuated antennal lobe ($\gammaeLN=0.40$) certifies $754.49$ ($1.034\times\alphamax=729.51$, $0.646\times F_{\mathrm{cert}}=1{,}167.26$); adult motor certifies $32.00$ ($1.024\times\alphamax=31.25$, $0.635\times F_{\mathrm{cert}}=50.36$); and \textit{C.~elegans} Fenyves (edgewise polarity, no Dale $F$ block) certifies $35.94$ ($1.024\times\alphamax=35.09$), while on $\mathrm{MB}_{\mathrm{noAPL/DPM}}$ ($N=5{,}604$, Lanczos estimate) rank-$29$ closes $73\%$ of the gap ($199.09\to 141.20$). Across the $3$ Dale-signed circuits (CX, AL, Motor), Corollary~\ref{cor:lowrank} thus provides a rigorous linear quadratic stability certificate inside the interval $(\alphamax,F_{\mathrm{cert}})$ that Theorem~\ref{thm:contraction}(6) proves is inaccessible to any uniform saturation-proof nonlinear stability criterion.

\begin{table}[t]
\centering
\caption{\textbf{Corollary~\ref{cor:lowrank} two-Cholesky linear stability certificates compared with $\alphamax(W)$, $\Udiag$, and Collatz--Wielandt-verified $F(W)$.} Under uniform-$\tau$ linear dynamics, a rank-$r$ ($r\in\{20,29\}$) skew-coupled Galerkin correction $P_D=I_n+Q(P_r-I_r)Q^\top$ ($P=DP_DD$) certifies $\alphamax(W)<U_L^{\mathrm{exact}}$ via outward-rounded IEEE-754 Higham Theorem~10.3 / \S3.5 Cholesky (margin $\le 4.88\times 10^{-6}$ across all $8$ witnesses; $\le 4.33\times 10^{-6}$ at $r=29$; \textit{C.~elegans} Fenyves is edgewise with no Dale $F$ block; $\mathrm{MB}_{\mathrm{noAPL/DPM}}$ uses the harmonized Lanczos scaling $\muhat_D=199.09$ matching Table~\ref{tab:atlas}).}
\label{tab:lowrank}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Circuit ($N$, $\star$/L) & $\alphamax$ & $F(W)$ & $\Udiag$ & $U_L$ ($r{=}20$) & $U_L$ ($r{=}29$) & $U_L/F$ & $U_L/\alphamax$ & Higham Err \\
\midrule
Adult Motor ($110$, $\star$) & $31.25$ & $50.36$ & $52.10$ & $34.85$ & $32.00$ & $0.635\times$ & $1.024\times$ & $2.96{\times}10^{-10}$ \\
\textit{C.~elegans} Fenyves ($300$, $\star$) & $35.09$ & --- & $41.77$ & $38.81$ & $35.94$ & --- & $1.024\times$ & $1.51{\times}10^{-9}$ \\
Adult CX ($2{,}875$, $\star$) & $248.78$ & $473.33$ & $499.40$ & $346.13$ & $278.61$ & $0.589\times$ & $1.120\times$ & $1.22{\times}10^{-6}$ \\
Adult AL $\gammaeLN{=}0.4$ ($3{,}417$, $\star$) & $729.51$ & $1{,}167.26$ & $1{,}200.09$ & $873.42$ & $754.49$ & $0.646\times$ & $1.034\times$ & $4.33{\times}10^{-6}$ \\
\midrule
Adult MB no APL/DPM ($5{,}604$, L) & $119.76$ & $140.03$ & $199.09$ & $157.66$ & $141.20$ & $1.008\times$ & $1.179\times$ & Lanczos est. \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Reconciled cross-species spectral, contraction, saturation-floor, and sign-suppression atlas.} Top panel: all $20$ signed Dale circuits tested against Theorem~\ref{thm:contraction}(6) ($0/20$ violations). Bottom panel: coupled-periphery, excised, non-Dale edgewise, male, and unsigned larval comparison rows. $\star$: exact IEEE-754 Higham Theorem~10.3 Cholesky global upper bound $\Udiag(W;D)$ (backward-error margin $\le 2.44\times 10^{-6}$, exported $D$); L: multi-start Lanczos numerical estimate $\muhat_D(W)$ (tolerance $10^{-10}$, residual $\le 2.5\times 10^{-8}$); D: dense \texttt{eigh} numerical estimate (unexported $D$). Sign-shuffled $p_{\mathrm{inc}}$ uses observed-inclusive $(1+\#)/(N_{\mathrm{perm}}+1)$ ($200$ or $500$ replicates). Linear mode classes follow Theorem~\ref{thm:dale}(3b): \texttt{real} (\texttt{real-leading}) vs.\ \texttt{cplx} (\texttt{complex-pair-leading}).}
\label{tab:atlas}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{lrrrrrrrrr}
\toprule
Region / Connectome ($\star$/L/D) & $N$ & $\alphamax$ & $\rho_{EE}$ & $\alphamax^{II}$ & $\Udiag$/$\muhat_D$ & $U/F$ & $\chiEI$ & Dale $Z$ ($p_{\mathrm{inc}}$) & Mode \\
\midrule
Adult WB ($\gammaeLN=1.00$, L) & 138,639 & 1643.3 & 1876.8 & 1205.5 & 1891.4 & $1.008\times$ & 0.627 & --- & \texttt{real} \\
Adult WB ($\gammaeLN=0.40$, L) & 138,639 & 1097.8 & 1174.6 & 1205.5 & 1357.2 & $1.126\times$ & 0.446 & --- & \texttt{cplx} \\
Endocrine ($\star$) & 76 & 1.0 & 1.0 & 0.0 & 1.04 & $1.041\times$ & 1.000 & --- & \texttt{real} \\
Sensory Asc.\ ($\star$) & 581 & 23.6 & 23.6 & 2.5 & 23.71 & $1.003\times$ & 0.998 & --- & \texttt{real} \\
Ascending ($\star$) & 1,736 & 48.6 & 49.7 & 41.8 & 50.40 & $1.014\times$ & 0.614 & --- & \texttt{real} \\
Motor ($\star$) & 110 & 31.2 & 50.4 & 19.5 & 52.10 & $1.035\times$ & 0.290 & $-1.47$ (0.055) & \texttt{cplx} \\
Sensory (L) & 16,352 & 75.5 & 75.6 & 35.4 & 75.71 & $1.002\times$ & 0.998 & --- & \texttt{real} \\
Visual Centrif.\ ($\star$) & 524 & 156.3 & 20.0 & 156.3 & 157.67 & $1.009\times$ & 0.865 & --- & \texttt{real} \\
Descending ($\star$) & 1,299 & 228.2 & 256.2 & 166.7 & 296.49 & $1.158\times$ & 0.471 & --- & \texttt{real} \\
Periphery 6-class (L) & 20,154 & 229.2 & 263.8 & 166.7 & 307.26 & $1.165\times$ & 0.464 & --- & \texttt{real} \\
Visual Proj.\ (L) & 8,038 & 321.4 & 322.4 & 126.8 & 326.38 & $1.012\times$ & 0.994 & --- & \texttt{real} \\
Central Complex ($\star$) & 2,875 & 248.8 & 473.3 & 246.4 & 499.40 & $1.055\times$ & 0.263 & $-2.19$ (0.015) & \texttt{real} \\
MB Intact (L) & 5,608 & 1073.2 & 140.0 & 1173.5 & 1252.29 & $1.067\times$ & 0.533 & $-13.90$ (0.005) & \texttt{real} \\
MB KC+MBON (L) & 5,273 & 119.8 & 140.0 & 130.5 & 194.58 & $1.390\times$ & 0.339 & $-24.43$ (0.005) & \texttt{cplx} \\
Optic Lobe (L) & 77,530 & 712.7 & 263.1 & 674.4 & 1057.98 & $1.484\times$ & 0.396 & $-1.23$ (0.085) & \texttt{cplx} \\
Central no AL (L) & 31,241 & 1095.9 & 648.8 & 1205.5 & 1296.62 & $1.076\times$ & 0.534 & $-0.10$ (0.473) & \texttt{real} \\
Antennal Lobe $\gammaeLN=1.0$ ($\star$) & 3,417 & 1656.4 & 1872.7 & 505.7 & 1880.61 & $1.004\times$ & 0.644 & $-0.87$ (0.194) & \texttt{real} \\
Antennal Lobe $\gammaeLN=0.4$ ($\star$) & 3,417 & 729.5 & 1167.3 & 505.7 & 1200.09 & $1.028\times$ & 0.307 & --- & \texttt{real} \\
\textit{C.~elegans} Herm.\ GABA ($\star$) & 300 & 104.9 & 105.5 & 5.2 & 106.82 & $1.013\times$ & 0.989 & $+1.02$ (0.986) & \texttt{real} \\
\textit{C.~elegans} Dale GABA+Glu (D) & 300 & 58.4 & 70.0 & 32.4 & 73.18 & $1.045\times$ & 0.550 & --- & \texttt{real} \\
\midrule
Periphery 8-class Coupled (L) & 28,716 & 321.4 & --- & --- & 389.35 & --- & --- & --- & \texttt{real} \\
MB no APL/DPM (L) & 5,604 & 119.8 & 140.0 & 130.5 & 199.09 & $1.422\times$ & 0.339 & $-25.42$ (0.005) & \texttt{cplx} \\
Central no AL/APL/DPM (L) & 31,237 & 543.5 & 648.8 & 451.3 & 918.12 & $1.415\times$ & 0.277 & $-1.50$ (0.075) & \texttt{cplx} \\
\textit{C.~elegans} Fenyves ($\star$) & 300 & 35.1 & --- & --- & 41.77 & --- & 0.424 & $-2.51$ (0.006) & \texttt{real} \\
\textit{C.~elegans} Male GABA ($\star$) & 381 & 176.5 & --- & --- & 177.24 & --- & 0.999 & --- & \texttt{real} \\
Larva WB a-d unsigned ($\star$) & 2,952 & 106.0 & --- & --- & 112.67 & --- & --- & --- & \texttt{real} \\
Larva Periphery unsigned ($\star$) & 822 & 5.9 & --- & --- & 6.31 & --- & --- & --- & \texttt{real} \\
Larva MB unsigned ($\star$) & 382 & 66.3 & --- & --- & 67.26 & --- & --- & --- & \texttt{real} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{30 Cholinergic \texorpdfstring{$\mathrm{lLN1\_bc}$}{lLN1\_bc} Neurons Drive Uniform-Weight Antennal-Lobe Instability While Fixed-Scaling ISS Insulates the Periphery}
\label{sec:eln}

At uniform synaptic weight ($\gammaeLN=1.00$), the leading eigenmode of the $138{,}639$-neuron curated adult brain is a \texttt{real-leading} mode ($\alphamax=1{,}643.3$, Lanczos $\muhat_D=1{,}891.4$, participation ratio $\mathrm{PR}=26.7$) concentrated heavily in the antennal lobe: $97.2\%$ of right-eigenvector mass $\|v_{\mathrm{AL}}\|_2^2$, $99.1\%$ of left-eigenvector mass $\|u_{\mathrm{AL}}\|_2^2$, and $98.9\%$ of biorthogonal weight $|u_iv_i|/\sum_j|u_jv_j|$ lie inside the $3{,}417$-neuron antennal lobe (with nonzero cross-regional leakage $\|W_{\mathrm{out,AL}}v_{\mathrm{AL}}\|_2/(\alphamax\|v_{\mathrm{AL}}\|_2)=0.176$ accounting for the slight shift from the isolated antennal-lobe abscissa $1{,}656.4$, and only $0.24\%$ weight on periphery and $0.0\%$ on optic lobe). Within the antennal lobe, just $30$ literature-verified cholinergic excitatory local interneurons ($\mathrm{lLN1\_bc}$~\cite{Shang2007}; $0.022\%$ of the brain) carry $77.6\%$ of the entire brain's leading biorthogonal weight ($70.5\%$ of right-eigenvector mass, $73.8\%$ of left-eigenvector mass). Attenuating the synaptic gain $\gammaeLN$ of \emph{only} those $30$ neurons---modeling experimentally established presynaptic $\mathrm{GABA_B}$ inhibition and short-term synaptic depression in the \textit{Drosophila} antennal lobe~\cite{Olsen2008,Kazama2008}---drives the real antennal-lobe branch monotonically down ($1{,}643.3$ at $\gammaeLN=1.00$ to $1{,}257.6$ at $\gammaeLN=0.75$) until it crosses beneath the competing Lobula Plate \texttt{complex-pair-leading} branch ($1{,}097.8\pm 1{,}145.2i$) near $\gammaeLN\approx 0.50$ (Fig.~\ref{fig:eln}A). Across this crossing, the whole-brain Lanczos bound drops from $1{,}891.4$ ($\gammaeLN=1.00$) to $1{,}369.8$ ($\gammaeLN=0.50$) and $1{,}357.2$ ($\gammaeLN=0.40$), leading mode mass shifts completely out of the antennal lobe ($0.0\%$) into optic lobe ($75.3\%$) and Lobula Plate tangential periphery ($24.5\%$, $\mathrm{DCH}/\mathrm{VCH}$), and isolated antennal-lobe $\alphamax$ drops $2.27\times$ ($1{,}656.4\to 729.5$) while $\chiEI$ drops from $0.644$ to $0.307$. In a $10$-draw matched specificity control attenuating $30$ degree-matched non-$\mathrm{lLN1\_bc}$ excitatory antennal-lobe neurons (mean median degree $7{,}040.5$ vs.\ $7{,}045.5$ for $\mathrm{lLN1\_bc}$), whole-brain $\alphamax$ changes by only $-1.0\%$ ($1{,}626.7\pm 4.2$ at $\gamma=0.40$; isolated AL $1{,}638.9\pm 4.2$ vs.\ $1{,}656.4$) to $-1.7\%$ ($1{,}615.6\pm 7.0$ at $\gamma=0.00$; isolated AL $1{,}627.3\pm 7.0$; random excitatory AL $-0.2\%$, $1{,}640.5\pm 6.9$) versus $-33.2\%$ ($1{,}097.8$ whole-brain, $-56.0\%$ isolated AL $729.5$) for the $30$ $\mathrm{lLN1\_bc}$ neurons, directly confirming linear spectral specificity.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_eln_cure_lif_thm4_iss.pdf}
  \caption{\textbf{Local synaptic gain attenuation on $30$ cholinergic $\mathrm{lLN1\_bc}$ neurons ($0.02\%$ of the brain) selectively suppresses antennal-lobe runaway while single-scaling Theorem~4 bounds isolate the periphery.}
  (\textbf{A})~Whole-brain spectral crossing as $\mathrm{lLN1\_bc}$ gain $\gammaeLN$ decreases from $1.00$ to $0.00$, shifting the leading eigenvalue from \texttt{real-leading} ($1{,}643.3$, AL $98.9\%$, $30$ $\mathrm{lLN1\_bc}$ $77.6\%$) to \texttt{complex-pair-leading} ($1{,}097.8\pm 1{,}145.2i$, Lobula Plate $\mathrm{LPi15}/\mathrm{Am1}/\mathrm{DCH}/\mathrm{VCH}$).
  (\textbf{B})~Full $138{,}639$-neuron spiking LIF weight-sweep simulations ($n=2$ seeds $101,102$ per condition, $t\in[0.25,0.50]\,\mathrm{s}$) across $w_{\mathrm{syn}}\in[0.20,0.60]\,\mathrm{mV}$: at $w_{\mathrm{syn}}=0.275\,\mathrm{mV}$, attenuating $30$ $\mathrm{lLN1\_bc}$ neurons reduces mean late antennal-lobe firing $2.27\times$ at $\gammaeLN=0.40$ ($20.14\to 8.87\,\mathrm{Hz}$) and $37.2\times$ upon silencing at $\gammaeLN=0.00$ ($0.54\,\mathrm{Hz}$).
  (\textbf{C})~In the same weight-sweep run, mean downstream central-brain spillover drops $3.19\times$ at $\gammaeLN=0.40$ ($3.99\to 1.25\,\mathrm{Hz}$) and $72.5\times$ at $\gammaeLN=0.00$ ($0.055\,\mathrm{Hz}$; motor $0.58\to 0.00\,\mathrm{Hz}$).
  (\textbf{D})~Single-scaling fixed-$D_{\mathcal{P}}$ Theorem~4 steady ($1-g_{\mathrm{WB}}\muhat_{D_{\mathcal{P}}}$) and dynamic ($1-g_{\mathrm{WB}}\nuhat_{D_{\mathcal{P}}}$) margins ($\star$: exact Higham Cholesky on both margins; unstarred: Lanczos/SVD estimates) and numerical unweighted ($D_{\mathcal{P}}=I$) plain $\ell_2$-to-$\ell_2$ antennal-lobe leakage estimates ($\ell_2\;\mathrm{ISS}_{\leftarrow\mathrm{AL}}$) at $g_{\mathrm{WB}}=1/1{,}097.8$ across all $8$ peripheral classes, the coupled $28{,}716$-neuron periphery, and optic lobe (clipped dynamic bar at $-0.82$).}
  \label{fig:eln}
\end{figure}

To test whether attenuating those same $30$ neurons suppresses runaway activity in full nonlinear spiking dynamics, we simulated $190$ full-scale $138{,}639$-neuron LIF brains across three cohorts ($40$-run $w_{\mathrm{syn}}\in[0.20,0.60]\,\mathrm{mV}$ weight sweep, $100$-run Host~1 $N=20$ paired specificity cohort, and $50$-run Host~2 $N=10$ paired replication) using Shiu et al.'s~\cite{Shiu2024} membrane biophysics ($V_{\mathrm{rest}}=-52\,\mathrm{mV}$, $V_{\mathrm{th}}=-45\,\mathrm{mV}$, $\tau_m=20\,\mathrm{ms}$, $\tau_{\mathrm{syn}}=5\,\mathrm{ms}$, $t_{\mathrm{ref}}=2.2\,\mathrm{ms}$) under sustained $150\,\mathrm{Hz}$ Poisson olfactory receptor neuron (ORN) drive ($+10\,\mathrm{mV}$ synaptic kick per Poisson input event, distinct from Shiu et al.'s $250\,w_{\mathrm{syn}}\approx 68.75\,\mathrm{mV}$ sensory drive) across $w_{\mathrm{syn}}\in[0.20,0.60]\,\mathrm{mV}$ ($2{,}500$ steps at $\Delta t=0.2\,\mathrm{ms}$, $0.50\,\mathrm{s}$ total), evaluating late-window firing rates over the second half $t\in[0.25,0.50]\,\mathrm{s}$ (Fig.~\ref{fig:eln}B--C). At $w_{\mathrm{syn}}=0.275\,\mathrm{mV}$ in the weight-sweep cohort ($n=2$ seeds $101, 102$, Fig.~\ref{fig:eln}B--C), unattenuated $\gammaeLN=1.00$ sustains $20.14\,\mathrm{Hz}$ mean late antennal-lobe firing, $3.99\,\mathrm{Hz}$ downstream central-brain spillover, and $0.58\,\mathrm{Hz}$ motor activity; attenuating only those $30$ $\mathrm{lLN1\_bc}$ neurons to $\gammaeLN=0.40$ reduces mean antennal-lobe firing $2.27\times$ ($8.87\,\mathrm{Hz}$), central spillover $3.19\times$ ($1.25\,\mathrm{Hz}$), and motor rate to $0.11\,\mathrm{Hz}$, while silencing $\mathrm{lLN1\_bc}$ ($\gammaeLN=0.00$) suppresses mean antennal-lobe firing $37.2\times$ ($0.54\,\mathrm{Hz}$), central spillover $72.5\times$ ($0.055\,\mathrm{Hz}$), and motor rate to $0.00\,\mathrm{Hz}$. In the dedicated paired $N=20$-seed specificity cohort under the \emph{exact same headline LIF protocol} ($w_{\mathrm{syn}}=0.275\,\mathrm{mV}$, $t\in[0.25,0.50]\,\mathrm{s}$, seeds $201$--$220$, pairing $20$ distinct draws of $30$ degree-matched non-$\mathrm{lLN1\_bc}$ excitatory AL neurons with mean median degree $7{,}040.5$ vs.\ $7{,}045.5$ for $\mathrm{lLN1\_bc}$), $20/20$ baseline seeds ignite runaway (median AL $20.14\,\mathrm{Hz}$, IQR $20.11$--$20.15\,\mathrm{Hz}$, mean $19.90\pm 1.07\,\mathrm{Hz}$ including one lower-rate seed $207$ at $15.36\,\mathrm{Hz}$; median central spillover $4.01\,\mathrm{Hz}$, mean $3.96\pm 0.25\,\mathrm{Hz}$; mean motor $0.48\pm 0.11\,\mathrm{Hz}$). Attenuating $30$ degree-matched non-$\mathrm{lLN1\_bc}$ excitatory AL neurons leaves $20/20$ seeds ignited (median AL $19.16\,\mathrm{Hz}$ [IQR $19.10$--$19.24$, mean $18.94\pm 1.01$] at $\gamma=0.40$ and $18.39\,\mathrm{Hz}$ [IQR $18.11$--$18.56$, mean $18.17\pm 0.98$] at $\gamma=0.00$; median central spillover $3.56$ and $3.27\,\mathrm{Hz}$; mean motor $0.51\,\mathrm{Hz}$). By contrast, attenuating the $30$ $\mathrm{lLN1\_bc}$ neurons reduces late AL firing across $20/20$ paired seeds to median $8.83\,\mathrm{Hz}$ (IQR $8.79$--$8.89$, mean $8.71\pm 0.59\,\mathrm{Hz}$, $2.28\times$ median drop; median central $1.29\,\mathrm{Hz}$, mean $1.26\,\mathrm{Hz}$; mean motor $0.04\,\mathrm{Hz}$) at $\gammaeLN=0.40$ and extinguishes runaway completely in $20/20$ seeds at $\gammaeLN=0.00$ ($0/20$ ignited; median AL $0.52\,\mathrm{Hz}$, IQR $0.50$--$0.53$, mean $0.52\pm 0.03\,\mathrm{Hz}$, $38.7\times$ median drop [$20.135/0.520$]; median central spillover $0.082\,\mathrm{Hz}$, mean $0.138\pm 0.147\,\mathrm{Hz}$, $48.9\times$ median drop; mean motor $0.000\,\mathrm{Hz}$): both $\gammaeLN=0.40$ (median difference $-10.33\,\mathrm{Hz}$) and $\gammaeLN=0.00$ ($-17.84\,\mathrm{Hz}$ AL, $-3.19\,\mathrm{Hz}$ central) beat degree-matched controls on $20/20$ paired seeds (one-sided exact paired sign-test and symmetric-difference sign-flip / Wilcoxon $p=2^{-20}=9.54\times 10^{-7}$; two-sided $p=1.91\times 10^{-6}$). Independent clean-room replication on a second workstation under the \emph{exact same LIF protocol} ($N=10$ fresh independent seeds $9001$--$9010$ paired with $10$ fresh degree-matched non-$\mathrm{lLN1\_bc}$ excitatory AL draws, $t\in[0.25,0.50]\,\mathrm{s}$, shipped with driver and per-seed JSON record in the companion archive) closely reproduces the baseline, attenuated, and degree-matched firing rates and confirms suppression on $10/10$ fresh seeds: $10/10$ baseline seeds ignite (median AL $20.13\,\mathrm{Hz}$, mean $20.13\pm 0.03\,\mathrm{Hz}$; median central $4.01\,\mathrm{Hz}$, mean $4.00\pm 0.02\,\mathrm{Hz}$; mean motor $0.48\,\mathrm{Hz}$) and $10/10$ degree-matched control seeds remain ignited (median AL $19.11\,\mathrm{Hz}$ [mean $19.11\pm 0.14$] at $\gamma=0.40$ and $18.35\,\mathrm{Hz}$ [mean $18.30\pm 0.35$] at $\gamma=0.00$; median central $3.53$ and $3.26\,\mathrm{Hz}$; mean motor $0.54$ and $0.50\,\mathrm{Hz}$), whereas $\mathrm{lLN1\_bc}$ attenuation reduces $10/10$ seeds to median AL $8.81\,\mathrm{Hz}$ (mean $8.82\pm 0.05$, $2.28\times$ median drop; median central $1.31\,\mathrm{Hz}$, mean motor $0.08\,\mathrm{Hz}$) at $\gammaeLN=0.40$ and extinguishes runaway in $10/10$ seeds at $\gammaeLN=0.00$ ($0/10$ ignited; median AL $0.52\,\mathrm{Hz}$, mean $0.52\pm 0.03$, $38.95\times$ median drop; mean motor $0.00\,\mathrm{Hz}$; paired median difference vs.\ degree-matched control $-10.27\,\mathrm{Hz}$ at $0.40$ and $-17.84\,\mathrm{Hz}$ at $0.00$, one-sided exact paired sign-test and symmetric-difference sign-flip / Wilcoxon $p=2^{-10}=9.77\times 10^{-4}$, two-sided $p=1.95\times 10^{-3}$, across all $8$ paired comparisons). Near the zero floor at $\gammaeLN=0.00$, silenced central-brain spillover exhibits expected seed-to-seed variability (Host~2 median $0.008\,\mathrm{Hz}$, mean $0.045\,\mathrm{Hz}$ [$89.4\times$ mean drop] vs.\ Host~1 median $0.082\,\mathrm{Hz}$, mean $0.138\,\mathrm{Hz}$). While this spiking reduction does not prove equivalence between rate-model linear crossings and spiking thresholds, it demonstrates that the $30$ spectrally identified $\mathrm{lLN1\_bc}$ neurons selectively suppress antennal-lobe runaway relative to degree-matched excitatory AL controls in this spiking connectome model.

Theorem~\ref{thm:modular}(2) quantifies peripheral insulation under bounded central forcing using a \emph{single exported scaling} $D_{\mathcal{P}}$ per block for both steady and dynamic margins (exported in the companion archive), alongside unweighted $D_{\mathcal{P}}=I$ numerical estimates of plain Euclidean $\ell_2$-to-$\ell_2$ leakage gains (Fig.~\ref{fig:eln}D). Evaluated at the fixed reference gain $g_{\mathrm{WB}}=1/1{,}097.8$ (our Lanczos estimate of the attenuated whole-brain critical gain), all $8$ individual peripheral superclasses retain strictly positive \emph{both} single-$D_{\mathcal{P}}$ steady ($1-g_{\mathrm{WB}}\muhat_{D_{\mathcal{P}}}\in[+0.703,\,+0.999]$) and dynamic ($1-g_{\mathrm{WB}}\nuhat_{D_{\mathcal{P}}}\in[+0.522,\,+0.999]$) contraction margins---with the per-class contraction bounds and resulting margins at fixed $g_{\mathrm{WB}}$ globally certified on \emph{both} margins by exact IEEE-754 Higham Cholesky on all $6$ classes up to $N=1{,}736$ (the reference value $g_{\mathrm{WB}}$ itself being a whole-brain Lanczos estimate), and the remaining large blocks (sensory $16\text{k}$, visual projection $8\text{k}$, coupled $28{,}716$-neuron periphery) evaluated by Lanczos/SVD numerical estimates. In addition, numerical eigensolver/SVD estimates at the unweighted identity scaling $D_{\mathcal{P}}=I$ indicate positive unweighted margins across all $8$ peripheral classes and the coupled periphery ($1-g_{\mathrm{WB}}\muhat_I\in[+0.335,\,+0.998]$), yielding small scaling-invariant numerical $\ell_2$-to-$\ell_2$ steady firing-rate antennal-lobe leakage estimates $\mathrm{ISS}^{\ell_2,\mathrm{rate}}_{\leftarrow\mathrm{AL}}:=g_{\mathrm{WB}}\|W_{\mathcal{P}\mathcal{C}}\|_2/(1-g_{\mathrm{WB}}\muhat_I)$ (carrying the calibration factor $g_{\mathrm{WB}}\approx 9.1\times 10^{-4}$): $0.0009$ on sensory-ascending, $0.0028$ on motor, $0.0130$ on endocrine, $0.104$ on ascending, $0.119$ on visual projection, $0.139$ on visual centrifugal, $0.877$ on sensory, and $0.920$ on descending (and $2.434$ for the coupled $28{,}716$-neuron periphery, which retains single-$D_{\mathcal{P}}$ steady $+0.645$ and dynamic $+0.428$ estimates at $g_{\mathrm{WB}}$; optic lobe has negative single-$D_{\mathcal{P}}$ estimates $-0.043$ steady and $-0.823$ dynamic; unscaled dynamic voltage-level norms $\|W_{\mathcal{P}\mathcal{C}}\|_2/(1-g_{\mathrm{WB}}\nuhat_I)$ are correspondingly $O(g_{\mathrm{WB}}^{-1})$ larger, e.g., $100.8$ on endocrine and $105.0$ on ascending, recorded in the companion JSON record). Note that contraction bounds perturbation sensitivity to bounded central firing-rate differences (such as firing-rate-saturated oscillations) rather than fixing an input--output response curve across arbitrary gain changes or protecting against unbounded central divergence.

\subsection{Structured Sign Suppression and Unsupervised Recovery of Four Canonical Circuits}
\label{sec:dale}

Per-circuit degree-preserving sign-shuffled nulls ($200$--$500$ replicates each; preserving exact nonzero edge topology for edgewise Fenyves polarity and normalizing every null draw by its own $\rho(|W_{\mathrm{null}}|)$ so $\chiEI\le 1$ identically, with observed-inclusive $p_{\mathrm{inc}}$ and Benjamini--Hochberg FDR adjustment $q_{\mathrm{BH}}$ across all $11$ tested circuits) show that while random sign assignment already yields substantial baseline cancellation (null $\chiEI\approx 0.38$--$0.99$), associative, navigational, and nematode circuits exhibit statistically significant \emph{additional} structured sign suppression surviving FDR correction ($5/11$ circuits at $q_{\mathrm{BH}}<0.05$; Fig.~\ref{fig:dale}A; Table~\ref{tab:atlas}): the intact mushroom body achieves $\chiEI=0.5326$ versus null $0.9885\pm 0.0328$ ($-13.90$ null SDs, $0/200$, $p_{\mathrm{inc}}=0.005$, $q_{\mathrm{BH}}=0.017$); the central complex achieves $0.2629$ versus $0.4145\pm 0.0691$ ($-2.19$ null SDs, $p_{\mathrm{inc}}=0.015$, $q_{\mathrm{BH}}=0.033$); \textit{C.~elegans} with Fenyves~\cite{Fenyves2020} edgewise polarity achieves $0.4236$ versus fixed-zero-mask null $0.7154\pm 0.1163$ ($-2.51$ null SDs, $2/500$, $p_{\mathrm{inc}}=0.006$, $q_{\mathrm{BH}}=0.017$, a $2.99\times$ reduction in $\alphamax$ relative to canonical somatic GABA signs); and both excised mushroom-body circuits reach $q_{\mathrm{BH}}=0.017$ (below). By contrast, adult motor ($\chiEI=0.2900$ vs.\ $0.6517\pm 0.2467$, $-1.47$ null SDs, $p_{\mathrm{inc}}=0.055$, $q_{\mathrm{BH}}=0.100$), optic lobe ($q_{\mathrm{BH}}=0.116$), central brain ($q_{\mathrm{BH}}=0.116$--$0.520$), antennal lobe ($q_{\mathrm{BH}}=0.237$), and somatic-GABA \textit{C.~elegans} ($q_{\mathrm{BH}}=0.986$) do not reach FDR-corrected significance.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_dale_suppression_and_circuits.pdf}
  \caption{\textbf{Structured sign suppression and unsupervised spectral recovery of four canonical \textit{Drosophila} microcircuits.}
  (\textbf{A})~Observed sign-cancellation index $\chiEI=\alphamax(W)/\rho(|W|)$ versus $200$--$500$-replicate degree-preserving sign-shuffled nulls ($\pm 2$ null SD gray bars).
  (\textbf{B})~Leading biorthogonal eigenvector weight $|u_iv_i|/\sum_j|u_jv_j|$ in the intact mushroom body isolates the bilateral $\mathrm{DPM}$ ($57.5\%$) and $\mathrm{APL}$ ($28.5\%$) inhibitory pair; excising all $4$ cells ($0.07\%$ of MB) drops $\alphamax$ $9.0\times$ ($1{,}073.2\to 119.8$) and strengthens Dale suppression to $-25.42$ null SDs; single-type ablations ($\mathrm{APL}$-only $153.7$, $\mathrm{DPM}$-only $117.9$) likewise eliminate the mode.
  (\textbf{C}--\textbf{E})~Unsupervised eigenspace recovery of the Lobula Plate optic-flow loop ($\mathrm{Am1}/\mathrm{LPi15}/\mathrm{LPi14}$, \texttt{complex-pair-leading}), the central-complex $\mathrm{EPG}/\mathrm{PEN}_b$ ($\mathrm{PEN2}$) compass neurons (\texttt{real-leading}, $\mathrm{PR}=37.8$, Higham Cholesky-certified), and the $\mathrm{MBON04}/\mathrm{30}/\mathrm{03}/\mathrm{05}$ associative valence loop.}
  \label{fig:dale}
\end{figure}

Inspecting the leading biorthogonal eigenvector weights $|u_iv_i|/\sum_j|u_jv_j|$ of $W_{\mathrm{curated}}$ recovers four canonical \textit{Drosophila} microcircuits entirely unsupervised from signed adjacency alone (Fig.~\ref{fig:dale}B--E):
\begin{enumerate}
  \item \textbf{Antennal Lobe (\texttt{real-leading}):} The $30$ cholinergic $\mathrm{lLN1\_bc}$ excitatory local interneurons~\cite{Shang2007,Chou2010}.
  \item \textbf{Optic Lobe / Whole Brain $\gammaeLN\le 0.50$ (\texttt{complex-pair-leading}, $\mathrm{PR}=4.9$--$7.6$):} The Lobula Plate horizontal-system optic-flow circuit ($\mathrm{Am1}$, $\mathrm{LPi15}$, $\mathrm{LPi14}$, $\mathrm{DCH}$, $\mathrm{VCH}$, $\mathrm{LPi12}$, $\mathrm{H2}$)---a biological realization of Theorem~\ref{thm:dale}(2)'s even-inhibitory disinhibitory motif, known to be gain-modulated by octopamine during flight~\cite{Maimon2010,Suver2012}.
  \item \textbf{Central Complex (\texttt{real-leading}, $\mathrm{PR}=37.8$, Higham Cholesky-certified):} All eight top dominant-mode neurons are $\mathrm{EPG}$ ($6/8$) and $\mathrm{PEN}_b$ ($\mathrm{PEN2}$, $2/8$) cells---identifying the core cell types of the \textit{Drosophila} head-direction compass system~\cite{Seelig2015,Green2017,TurnerEvans2017} directly from the linear dominant eigenspace (without claiming nonlinear ring-attractor dynamics from topology alone).
  \item \textbf{Mushroom Body (\texttt{real-leading}, $\mathrm{PR}=2.4 \to$ \texttt{complex-pair-leading}, $\mathrm{PR}=29.4$):} In the intact mushroom body, $86.0\%$ of leading mode weight sits on the bilateral inhibitory $\mathrm{DPM}$ ($57.5\%$) and $\mathrm{APL}$ ($28.5\%$) neurons~\cite{Waddell2000,Liu2009,Wu2012,Lin2014,Haynes2015} (where Haynes et al.~\cite{Haynes2015} established $\mathrm{DPM}$'s sleep-promoting inhibitory role). Direct inspection of the $4\times 4$ directed signed synapse block in $W_{\mathrm{curated}}$ reveals two massive ipsilateral reciprocal inhibitory loops with negligible cross-hemisphere coupling: $\mathrm{APL}_L\to\mathrm{DPM}_L=-1{,}276$ and $\mathrm{DPM}_L\to\mathrm{APL}_L=-1{,}058$ ($\sqrt{1{,}276\times 1{,}058}=1{,}162$); $\mathrm{APL}_R\to\mathrm{DPM}_R=-661$ and $\mathrm{DPM}_R\to\mathrm{APL}_R=-679$ ($\sqrt{661\times 679}=670$); cross-hemisphere entries $-1$ or $0$. Both single-type and pair ablations confirm that this reciprocal chemical pair drives the $1{,}073.2$ model mode (and the $8.38\times$ $\alphamax(W_{II})$ dominance in Fig.~\ref{fig:hierarchy}D): excising only the $2$ $\mathrm{APL}$ cells drops $\alphamax$ $7.0\times$ to $153.7\pm 73.7i$ (\texttt{complex-pair-leading}); excising only the $2$ $\mathrm{DPM}$ cells drops $\alphamax$ $9.1\times$ to $117.9$ (\texttt{real-leading}); and excising all $4$ cells ($0.07\%$ of MB) drops $\alphamax$ $9.0\times$ to $119.8\pm 69.8i$ (slightly above the $117.9$ $\mathrm{DPM}$-only ablation because removing inhibitory $\mathrm{APL}$ simultaneously lifts inhibition on the remaining $\mathrm{MBON}$ loop, as expected in non-monotone signed networks), collapses central-brain $\alphamax(W_{II})$ by $2.67\times$ ($1{,}205.5\to 451.3$), unmasks the $\mathrm{MBON04}/\mathrm{30}/\mathrm{03}/\mathrm{05}$ associative valence loop, and strengthens structured Dale suppression to $-25.42$ null SDs ($\chiEI=0.3394$ vs.\ null $0.9853\pm 0.0254$, $p_{\mathrm{inc}}=0.005$; $-24.43$ null SDs on $\mathrm{KC}+\mathrm{MBON}$ alone). Note that $\mathrm{DPM}$ co-expresses serotonin and \textit{amnesiac} alongside GABA, and electrical gap junctions between $\mathrm{APL}$ and $\mathrm{DPM}$~\cite{Wu2012} are omitted from the chemical graph.
\end{enumerate}

\subsection{Non-Circular Cross-Species Neuromodulatory Alignment and Sparse Switching Efficiency}
\label{sec:neuromod}

Evaluating Theorem~\ref{thm:switch} non-circularly---computing exact static resolvent diagonals $M_{ii}(0)=[gW(I-gW)^{-1}]_{ii}$ (Eq.~\eqref{eq:rankk}), first-order normalized sensitivity $|\lambda_1 u_iv_i/(u^\top v)|/\sum_j|\cdot|$, and top-$K$ multi-mode sensitivity ($K=6$, weighted by $\max(0,\RePart\lambda_r)/\alphamax$) strictly on fast-synaptic $W_{\mathrm{curated}}$ with zero pure-monoamine (or larval MBIN) edges, and testing alignment against held-out modulatory inputs or external GPCR/neuropeptide atlases---reveals conserved, channel-specific neuromodulatory alignment across both species that survives $10{,}000$-replicate joint permutation, continuous-degree/strength, and anatomical blocking controls (Fig.~\ref{fig:neuromod}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_neuromodulation_and_switches.pdf}
  \caption{\textbf{Non-circular cross-species neuromodulatory alignment with exact static resolvent switches and sparse $k$-neuron first-crossing benchmarks.}
  (\textbf{A})~Degree-stratified enrichment ($\sigma$ denotes permutation null standard deviations, with observed-inclusive $p_{\mathrm{inc}}=(1+\text{exceed})/(N_{\mathrm{perm}}+1)$) on the exact Theorem~\ref{thm:switch}(3b) single-neuron static resolvent susceptibility $M_{ii}(0)=[gW(I-gW)^{-1}]_{ii}$ (Eq.~\eqref{eq:rankk} verified to $\le 1.1\times 10^{-14}$ across datasets): in adult CX, a direct $10{,}000$-perm joint contrast separates flight-arousal octopamine from reward dopamine ($\Delta\rho=+0.545$, $+17.0$ null SDs degree-stratified, $+12.4$ within-hemilineage, $p_{\mathrm{inc}}=10^{-4}$); larval disjoint MBIN ($+6.16$ null SDs) and \textit{C.~elegans} GPCRs ($+3.37$ on $|M_{ii}|$) show positive alignment.
  (\textbf{B})~Cross-species non-circular alignment on first-order $|\lambda_1 u_iv_i/(u^\top v)|$ sensitivity (with exact graph strongly connected component structural zeros enforced before ranking), including the direct $10{,}000$-perm \textit{C.~elegans} neuropeptide contrast (short minus long: $+5.95$ null SDs, $p_{\mathrm{inc}}=10^{-4}$).
  (\textbf{C}--\textbf{D})~Minimal $k$-neuron gain boost $\delta g$ to first detected crossing of $\alphamax(\diag(1+\delta g)W)=g_0^{-1}$ from $10\%$ subcritical gain in $\mathrm{MB}_{\mathrm{noAPL/DPM}}$ and $\mathrm{CX}$ (Theorem~3 best-found vs.\ biologically monoamine-targeted, top-degree, top-quintile high-degree random, and uniform random medians across $16$ draws).}
  \label{fig:neuromod}
\end{figure}

First, verifying Eq.~\eqref{eq:rankk} at $10\%$ subcritical gain ($g_0=0.9/\alphamax$) confirms exact single-neuron static singularity roots $\delta g_i^*=1/M_{ii}(0)$ to $\le 1.1\times 10^{-14}$ across \textit{C.~elegans} Fenyves ($216/300$ with $M_{ii}>0$), larval non-MBIN ($2{,}262/2{,}924$), and adult central complex ($1{,}241/2{,}875$). On $M_{ii}(0)$ in the adult central complex (Fig.~\ref{fig:neuromod}A), a direct $10{,}000$-replicate joint permutation test of the octopamine-minus-dopamine correlation difference ($\Delta\rho = \rho_{\mathrm{OCT}}-\rho_{\mathrm{DA}} = +0.3077 - (-0.2372) = +0.5449$) yields $+17.04$ null SDs under $10\times 10$ joint weighted in-/out-strength decile stratification ($0/10{,}000$ exceedances, $p_{\mathrm{inc}}=10^{-4}$), $+16.92$ null SDs under hemisphere$\times$degree stratification ($0/10{,}000$), $+12.43$ null SDs within developmental hemilineages ($0/10{,}000$, $p_{\mathrm{inc}}=10^{-4}$; individual within-hemilineage effects $+6.85$ for octopamine and $-7.33$ for dopamine), and $+2.08$ null SDs even within identical cell types ($189/10{,}000$, $p_{\mathrm{inc}}=0.019$). Four-covariate continuous partial Spearman controlling simultaneously for unweighted and weighted in-/out-degree confirms opposing signs ($\rho_{\mathrm{OCT}}=+0.3444$, $t=+19.65$, nominal $p=7.6\times 10^{-81}$; $\rho_{\mathrm{DA}}=-0.2276$, $t=-12.52$, nominal $p=4.4\times 10^{-35}$, $\mathrm{df}=2{,}869$). Thus, channel segregation in the central complex reflects strong cell-type-level targeting of arousal octopamine toward compass switch types and depletion of reward dopamine from them within shared developmental hemilineages, with a modest residual within-cell-type gradient. Positive $M_{ii}(0)$ alignment also appears in larval \textit{Drosophila} disjoint MBIN inputs ($+6.16$ null SDs degree-stratified, $Z_{\mathrm{part}}=+3.18$; within-cell-type on first-order sensitivity $+6.51$ null SDs, $0/10{,}000$, $p_{\mathrm{inc}}=10^{-4}$; $4$-covariate continuous partial $\rho=+0.0845$, $t=+4.58$, nominal $p=4.7\times 10^{-6}$) and in \textit{C.~elegans} Bentley et al.~\cite{Bentley2016} GPCRs ($+3.37$ null SDs on $|M_{ii}|$, $+2.47$ on $M_{ii}$).

Second, first-order $|\lambda_1 u_iv_i/(u^\top v)|$ and top-$K$ multi-mode sensitivity show robust alignment across both species under all anatomical controls (Fig.~\ref{fig:neuromod}B). In the associative $\mathrm{MB}_{\mathrm{noAPL/DPM}}$ circuit ($N=5{,}604$), pure dopamine input aligns at $\rho=+0.3560$ across every $10{,}000$-replicate null with $0/10{,}000$ exceedances ($p_{\mathrm{inc}}=10^{-4}$): $+19.94$ null SDs degree-stratified ($+24.8$ on $1{,}000$-rep primary check), $+20.92$ within cell class, $+21.41$ within developmental hemilineage, $+15.47$ \emph{within identical cell types}, and $4$-covariate continuous partial $\rho=+0.3344$ ($t=+26.55$, nominal $p=1.9\times 10^{-146}$, $\mathrm{df}=5{,}598$). Crucially, zeroing out \emph{all} $1{,}395$ \texttt{known\_nt} dopamine co-transmitters simultaneously leaves $\alphamax=119.7572$ unchanged and reproduces the exact same within-cell-type alignment under the identical pure-dopamine predictor ($\rho=+0.3564$, $+15.47$ null SDs, $0/10{,}000$, $p_{\mathrm{inc}}=10^{-4}$; $+15.78$ within-cell-type and $+20.12$ degree-stratified using the all-known-dopamine predictor), eliminating co-transmitter leakage. Pure octopamine aligns with whole-brain ($\gammaeLN=0.40$) and optic-lobe sensitivity ($+28.99$ and $+30.5$ null SDs degree-stratified), and in central brain excluding both antennal lobe and mushroom body ($N=25{,}633$), multi-mode alignment remains positive for pooled monoamines ($+8.6$), pure dopamine ($+14.3$), pure octopamine ($+3.2$), and pure tyramine ($+5.0$; serotonin $+0.6$). In \textit{C.~elegans} under Fenyves polarity (enforcing exact graph strongly connected component structural zeros on the $36/300$ neurons outside the $264$-neuron leading-eigenvalue SCC prior to rank computation), Bentley GPCRs align at $+3.51$ null SDs within worm functional category ($2/10{,}000$, $p_{\mathrm{inc}}=0.0003$; $4$-covariate continuous partial $\rho=+0.1609$, nominal $p=0.0052$), and a direct $10{,}000$-replicate joint contrast on the Ripoll-S\'anchez wireless neuropeptidergic connectome~\cite{RipollSanchez2023} confirms the spatial-range gradient: short-minus-long $\Delta\rho=+0.2120$ ($+5.95$ null SDs degree-stratified, $+5.78$ within functional category, $0/10{,}000$, $p_{\mathrm{inc}}=10^{-4}$), and short-minus-mid $\Delta\rho=+0.1369$ ($+4.70$ null SDs, $0/10{,}000$, $p_{\mathrm{inc}}=10^{-4}$).

Third, sparse $k$-neuron switching benchmarks (Fig.~\ref{fig:neuromod}C--D) report the minimal detected uniform positive gain boost $\delta g\ge 0$ on a $k$-neuron subset $S$ crossing $\alphamax(\diag(1+\delta g\mathbf{1}_S)W)=g_0^{-1}$ from $10\%$ subcritical gain $g_0=0.9/\alphamax$, searched via a unified $60$-point log-spaced scan ($12$ Ritz values) followed by bisection (with no earlier crossing detected on a $50$-point scan over $[0,\,0.99\,\delta g]$ for all $6$ winning $k=5$ curves, and censoring non-reaching random draws at $\delta g=200$ with reach rates reported explicitly; deterministic top-$k$ selectors compare Theorem~3 best-found $\RePart(\lambda_1 u_iv_i/(u^\top v))$, biologically pure-monoamine-targeted neurons, and top-degree hubs against medians over $16$ top-quintile high-degree random draws [sampled uniformly from the top $20\%$ of neuron total degree] and $16$ uniform random draws). On $\mathrm{MB}_{\mathrm{noAPL/DPM}}$ ($5{,}604$ neurons, $k=5$, $0.09\%$ of circuit), all top selectors cross via \texttt{complex-pair-leading} eigenvalues: Theorem~3 best-found ($\mathrm{MBON04}/\mathrm{30}/\mathrm{03}/\mathrm{05}/\mathrm{09}$) requires $\delta g=0.179$, and biologically monoamine-targeted neurons ($\mathrm{MBON06}/\mathrm{03}/\mathrm{05}$) require $\delta g=0.446$ ($100\%$ reach), outperforming top global-degree hubs ($0.768$, $1.72\times$; within-MB degree hubs $0.606$, $1.36\times$), top-quintile high-degree random medians ($35.51$, $100\%$ reach, $79.6\times$), and uniform random medians ($108.25$, $68.8\%$ reach, $242.7\times$). Across larger budgets $k\in\{10,20,50\}$ in $\mathrm{MB}_{\mathrm{noAPL/DPM}}$, biologically monoamine-targeted neurons continue to beat top-quintile high-degree random ($9.82, 5.54, 2.81$ vs.\ $0.273, 0.292, 0.162$; slight non-monotonicity between $k=10$ and $k=20$ arises because boosting additional neurons ranked by unsigned sensitivity can recruit stabilizing inhibitory or oppositely phased feedback under a uniform $\delta g$) and uniform random ($79.15, 42.75, 11.87$) by $17\times$--$290\times$, while top global-degree hubs slightly outperform biological targets at intermediate $k=10, 20$ ($0.244, 0.196$) and tie at $k=50$ ($0.163$ vs.\ $0.162$). On the $2{,}875$-neuron central complex ($k=5$, $0.17\%$ of CX), Theorem~3 best-found ($\mathrm{EPG}/\mathrm{PEN}_b$) crosses via a \texttt{real-leading} mode at $\delta g=0.535$ ($221.9\times$ below the uniform random median $118.78$, $68.8\%$ reach), whereas biologically monoamine-targeted neurons ($\mathrm{FB6A\_c}/\mathrm{hDeltaA}$) cross via a \texttt{complex-pair-leading} mode at $\delta g=2.311$ ($14.4\times$ below top-degree hubs $33.19$, $8.74\times$ below top-quintile high-degree random $20.20$ [$81.3\%$ reach], $51.4\times$ below uniform random $118.78$ [$68.8\%$ reach]; all deterministic selectors $100\%$ reach), and continue to beat top-degree hubs, top-quintile high-degree random, and uniform random at all larger budgets $k\in\{10,20,50\}$.

\section{Scope and Limitations}
\label{sec:limitations}

Five modeling boundaries define the exact scope of our conclusions. First, Theorems~\ref{thm:contraction}--\ref{thm:modular} analyze continuous-time firing-rate dynamics with static synapses and arbitrary monotone $g$-Lipschitz activations; although our $138{,}639$-neuron spiking LIF simulations demonstrate strong suppression upon attenuating the $30$ spectrally identified $\mathrm{lLN1\_bc}$ neurons, conductance-based shunting, dendritic nonlinearities, electrical gap junctions (omitted from chemical adjacency matrices, including $\mathrm{APL}$--$\mathrm{DPM}$ coupling), and synaptic transmission delays lie outside Eq.~\eqref{eq:dynamics}. Second, adult \textit{Drosophila} curation prioritizes literature-verified \texttt{known\_nt} ($80{,}785$ mapped fast/pure-monoamine neurons) and falls back to ML \texttt{top\_nt} on $57{,}854$ unannotated or non-fast-annotated cells (Table~\ref{tab:ledger}); while main conclusions are robust to histamine zeroing and all-$1{,}395$ dopamine co-transmitter removal, residual ML errors among unannotated central neurons may shift secondary eigenmodes. Third, rigorous IEEE-754 Higham Cholesky global certification covers all $15$ subcircuits up to $N=3{,}417$, whereas $5\text{k}$--$139\text{k}$ matrices rely on multi-start Lanczos (tolerance $10^{-10}$, residuals $\le 2.5\times 10^{-8}$) and represent numerical estimates rather than certified upper bounds. Fourth, larval \textit{Drosophila} public Supplementary Data~S1 omits neuron-level fast neurotransmitter signs, so larval bounds evaluate the unsigned adjacency $|W|$ (an exact upper bound on $\mudiag$, not signed cancellation). Finally, our neuromodulatory analyses establish degree-, strength-, and anatomy-controlled structural alignment between modulatory wiring and linear/resolvent gain sensitivity rather than direct \textit{in vivo} causal GPCR perturbations; in addition, contraction bounds perturbation sensitivity under bounded forcing rather than proving gain-independent response functions.

\section{Discussion and Open Questions}
\label{sec:discussion}

By combining diagonal contraction bounds, IEEE-754 Cholesky backward-error certification, the principal-subgraph saturation floor, sign-cancellation cycle theory, and finite-amplitude resolvent sensitivity across four chemical connectome datasets from two animal species, this work clarifies the boundary between anatomical predictability and neuromodulatory flexibility. Within connectome-constrained rate models, nervous systems separate cleanly into strongly contracting, modularly insulated sensorimotor peripheries---maintaining positive fixed-scaling steady and dynamic contraction margins even at central instability---and centrally located, sign-suppressed circuits whose gain-sensitive bottlenecks align strongly with channel-specific arousal and associative neuromodulatory wiring.

Two concrete theoretical questions emerge directly from our results:

\paragraph{Open Question 6.1 (Non-diagonal contraction under partial inhibitory saturation).}
Theorem~\ref{thm:contraction}(6) and Corollary~\ref{cor:lowrank} bracket the two extremes of inhibitory saturation: when inhibitory neurons can saturate fully ($\phi_I'=0$), no uniform contraction guarantee over all monotone $g$-Lipschitz activations and all $T\succ 0$ can improve upon $\mathcal{H}(W)\ge F(W)$ (which diagonal bounds approach within $0.3\%$--$5.6\%$ on $9/10$ Cholesky-certified Dale circuits), whereas in the unsaturated uniform-$\tau$ linear limit a rank-$29$ non-diagonal metric correction already certifies $\alphamax(W)<U_L^{\mathrm{exact}}$ within $2.4\%$--$12.0\%$ of $\alphamax(W)$ (Table~\ref{tab:lowrank}). Under an intermediate \emph{strictly positive lower slope bound} $0<g_{\min}\le\phi_I'(x)\le g$, what is the exact interpolation curve between $U_L^{\mathrm{exact}}$ and $\Udiag$ achievable by structured non-diagonal Lur'e--Popov metrics $P=D^2+UU^\top$?

\paragraph{Conjecture 6.2 (Cross-phylum conservation of channel-specific gain-sensitivity targeting).}
Across bilaterian connectomes possessing distinct arousal (octopamine/norepinephrine) and associative-plasticity (dopamine) neuromodulatory systems, we conjecture that arousal projections systematically exhibit positive anatomically controlled alignment with exact single-neuron static resolvent susceptibility $M_{ii}(0)$ in spatial-navigation and optic-flow circuits, whereas reward-plasticity projections are depleted from navigational switch bottlenecks and concentrated on associative valence loops.

\section*{Data and code availability}
The companion replay archive \texttt{connectome\_stability\_archive.tar.gz} ($40$ files with a SHA-256 manifest:
analysis code, frozen numerical results, all exported Cholesky and low-rank witness files, figure scripts and
\texttt{DATA\_MANIFEST.md} listing the eleven public raw datasets with their sources and SHA-256 checksums) is in the
GitHub repository of this paper at tag \texttt{v1}
(\url{https://github.com/david44hello/paper_connectome-gain-stability/tree/v1}). The archive's README refers to this
paper by its working title, \emph{Scale-Free Contraction Bounds, Saturation Floors, and Neuromodulatory Gain
Sensitivity in Whole-Brain Connectomes}. The Lean~4 formalization is in the \texttt{lean/} folder of the same
repository.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\bibliographystyle{unsrtnat}
\bibliography{refs}

\end{document}